\documentclass[11pt,a4paper]{article}
\usepackage[margin=2.6cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{calc,positioning}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Oct}{K_{2,2,2}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf{1}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Tn}{|\cT|}
\newcommand{\cinf}{c_\infty}
\newcommand{\Oset}{\mathrm{O}}

\DeclareMathOperator{\RT}{RT}
\hypersetup{pdftitle={The Ramsey--Turan density of the octahedron},
  pdfauthor={Jozsef Balogh, Ce Chen, Suyun Jiang, Hong Liu}}
\title{The Ramsey--Tur\'an density of the octahedron}
\author{J\'ozsef Balogh\thanks{Department of Mathematics, University of Illinois Urbana-Champaign, Urbana, IL, USA. E-mail: \href{mailto:jobal@illinois.edu}{jobal@illinois.edu}. Supported by NSF grants RTG DMS-1937241, FRG DMS-2152488, UIUC Campus Research Board Award RB26026, and the Simons Collaboration grant SFI-MPS-TSM-00013107.}
\and Ce Chen\thanks{Centro de Modelamiento Matem\'atico (CMM), Universidad de Chile, Santiago, Chile. E-mail: \href{mailto:ce.chen@cmm.uchile.cl}{ce.chen@cmm.uchile.cl}.}
\and Suyun Jiang\thanks{School of Artificial Intelligence, Jianghan University, Wuhan, Hubei, China. Supported by Hubei Provincial Natural Science Foundation of China (2025AFB666), and National Natural Science Foundation of China (11901246).
E-mail: \href{mailto:jiang.suyun@163.com}{jiang.suyun@163.com}.}
\and Hong Liu\thanks{ 
Academy of Mathematics and Systems Science, Chinese Academy of Sciences, Beijing 100190, China.
E-mail: \href{mailto:liuhong@amss.ac.cn}{liuhong@amss.ac.cn}.}
\and Ningyuan Yang\thanks{
School of Mathematical Sciences, Fudan University, Shanghai, China.
E-mail: \href{mailto:nyyang23@m.fudan.edu.cn}{nyyang23@m.fudan.edu.cn}.}
}
\date{December 29, 2026}

\begin{document}
\maketitle
\vspace{-2em}

\begin{abstract}
We prove that the Ramsey--Tur\'an density of the octahedron $\Oct$
is $1/8$, attaining the upper bound of Erd\H os, Hajnal, S\'os and
Szemer\'edi. Our construction has two equal parts with sublinear
independence numbers and cross density tending to $1/2$. A
sliding-window rule selects a Gaussian sum for each cross pair, and
a finite group controls how the coordinates used in these sums
change along internal edges to exclude the octahedron.
\end{abstract}
\section{Introduction}\label{sec:intro}

Ramsey--Tur\'an theory asks how many edges a graph can have when a fixed
subgraph is forbidden and the independence number is small. For a graph
$F$ and a real number $s>0$, write $\RT(n,F,s)$ for the largest number of
edges in an $F$-free graph $G$ on $n$ vertices with $\alpha(G)<s$.
Copies are taken as subgraphs, and the maximum is set to zero if the
family is empty. The Ramsey--Tur\'an density with normalization $n^2$ is
\[
  \theta(F)=\lim_{\eps\to 0}\limsup_{n\to\infty}
                         \frac{\RT(n,F,\eps n)}{n^2}.
\]
Replacing the independence number by the largest order of an induced
$K_p$-free subgraph gives the setting of Erd\H os, Hajnal, Simonovits, S\'os and Szemer\'edi~\cite{EHSSSz94}.
Simonovits and S\'os~\cite{SS} survey the classical theory and its extensions.

A central example is the construction of Bollob\'as and Erd\H os~\cite{BE}
of $K_4$-free graphs with sublinear independence number. Their graph has
two equal parts. Both induced graphs have small independence number,
and the edges between the parts occupy asymptotically half the possible
pairs. This gives $(1/8-o(1))n^2$ edges.

Erd\H os, Hajnal, S\'os and Szemer\'edi~\cite[Theorem~1 and p.~72]{EHSS83}
singled out the octahedron $\Oct$, the complete tripartite graph with
two vertices in each class. They proved $\theta(\Oct)\le 1/8$ and left
the value undetermined. Balogh and Lenz~\cite{BL} highlighted the
question of whether the density is positive; see also Liu, Reiher,
Sharifzadeh and Staden~\cite[Problem~C]{LRSS26}. Jordan~\cite{Jordan}
proved positivity with a Lean-verified construction. For every $c>0$,
that construction gives arbitrarily large $\Oct$-free graphs $G$ with
$\alpha(G)<c|V(G)|$ and $e(G)\ge(3/2048)|V(G)|^2$.

\begin{theorem}\label[theorem]{thm:main}
The Ramsey--Tur\'an density of the octahedron is $\theta(\Oct)=1/8$.
More precisely, for every $\eps,\zeta>0$ and all sufficiently large $n$,
there is an $\Oct$-free graph $G$ on $n$ vertices such that
\[
        \alpha(G)<\eps n,\qquad e(G)>\left(\frac18-\zeta\right)n^2 .
\]
Every sequence of $\Oct$-free graphs on $n$ vertices with independence
number $o(n)$ has at most $(1/8+o(1))n^2$ edges.
\end{theorem}

The upper bound is due to Erd\H os, Hajnal, S\'os and Szemer\'edi~\cite[Theorem~1]{EHSS83}; the new contribution here is the matching lower bound.
The two assertions give the same limit $1/8$ when the inner $\limsup$
in the definition of $\theta(\Oct)$ is replaced by $\liminf$.

All graphs are finite and simple. We write $e(G)$ for the number of edges and
$\alpha(G)$ for the independence number. Write $[q]=\{1,\dots,q\}$ for a
positive integer $q$, and let $P_1,P_2,P_3$ denote the three parts of size
two in $\Oct$. Finite sets carry the uniform measure unless specified
otherwise. We use the Euclidean norm for vectors and its induced
operator norm for matrices.


\section{The construction}\label{subsec:construction}
\subsection{Auxiliary data}

We first specify the auxiliary data for the construction, then define the extremal graph separately in \cref{subsec:extremal-graph}. The statements needed to justify the construction are collected in \cref{sec:statements}. \Cref{tab:params} in \cref{app:params} lists the parameters.

\paragraph{Step 0. Parameters and the order of choice.}
Fix $\rho\in(0,1/12)$; it controls all errors. The parameters are chosen in this order.
\begin{enumerate}[label=(\arabic*),itemsep=1pt]
\item An integer $L\ge2$ (the number of tests), a retention probability $\nu\in(0,1)$, and a threshold $\tau\in(0,1/10)$, such that
\begin{equation}\label{eq:density-choice}
\nu\Big(\frac{L}{2(L+1)}-(L+4)\tau\Big)>\frac12-\frac\rho2 .
\end{equation}
\item The integer $K=K(\rho,\nu,\tau)$ of \cref{prop:compatible}: Put $a=\rho/4$, $C=C_a$ (\cref{lem:gauss-conc}), $B_0=\lceil(2C/\tau)^4\rceil$, $B_1$ as in \cref{lem:omit}, $K=2B_1^2$ and $\sigma=a/2$.
\item The window parameters of Step 1: $\beta$, $\gamma$, $d$, $m$, $p$, $\cinf$, and then $\kappa$, $\lambda$ and the reflection lists of Step 2.
\item A large integer $M>K$ (the number of selector positions), with $h=\lceil M^{9/10}\rceil$.
\item The matrix alphabet of Step 6 and a small $\delta\in(0,1/2)$ (the size of moves), satisfying
\begin{equation}\label{eq:delta-choice}
\frac{K^2\delta}{\sigma}<\binom MK^{-1}.
\end{equation}
\item The selector alphabet sizes $q_1,\dots,q_M$ (\cref{lem:moves-in-families}).
\item Integers $R,m_0$ and the label group $\Gamma$ (Step 4), and the column graph $H$ (Step 9).
\item The common column vectors $Y_T$ (Step 6, \cref{lem:density}).
\end{enumerate}
Each later choice may depend on all earlier ones. Finally $n$ is taken large.

\paragraph{Step 1. Windows, scores and the good set $\cG$.}
Choose $\beta$ with $0<\beta<\min\{1/4,\tau/(4L)\}$, then $\gamma>0$ as in \cref{lem:good-set} (it depends on $\beta,\tau,L$ only), then $d$ large, and put
\[
m=\lfloor\beta d\rfloor,\qquad p=(L+1)d+1,\qquad \cinf=d^{1/4}.
\]
Split the coordinates of $y\in\R^p$ into \emph{blocks} $0,1,\dots,L$ of $d$ consecutive coordinates each, plus one \emph{extra coordinate}, the last one; $e$ denotes the last standard basis vector and $\Pi$ the orthogonal projection onto the first $p-1$ coordinates. For a block $v=(v_1,\dots,v_d)$ put
\[
A(v)=\max_{0\le j\le d-m}\frac{v_{j+1}+\dots+v_{j+m}}{\sqrt m},
\]
the best normalised sum over a \emph{window} of $m$ consecutive coordinates. Let $A_k(y)$ be this score of block $k$ and let $\chi(y)\in\{0,1,\dots,L\}$ be the block with the largest score (the smallest such index if there is a tie). For $k\in[L]$ place block $k$ followed by block $0$ on a circle of $2d$ positions, and let $D^\circ_k(y)$ be the largest normalised sum over the $2d$ cyclic windows of length $m$ on this circle. Let $\cG\subseteq\R^p$ be the set of $y$ with
\begin{enumerate}[label=(\roman*),itemsep=1pt]
\item every coordinate of $y$ has absolute value less than $\cinf$;
\item the $L+1$ block scores differ pairwise by more than $\gamma$;
\item on each of the $L$ circles the best cyclic window is unique and lies inside one block, so $D^\circ_k(y)=\max\{A_0(y),A_k(y)\}$.
\end{enumerate}
The index $\chi$ will select which test a column uses; index $0$ means ``reject''. \Cref{fig:circle} in \cref{sec:windows} shows a circle and its windows.

\paragraph{Step 2. Reflection lists and thresholds.}
Take $d$ large enough that the good-set bound holds and
\begin{equation}\label{eq:window-d}
10\cinf/\sqrt m<\gamma/5,
\end{equation}
which is possible since $\cinf=d^{1/4}$ and $m=\lfloor\beta d\rfloor$. Then choose $\kappa,\lambda>0$ with
\begin{equation}\label{eq:kappa-lambda}
(2\sqrt p\,\cinf+\lambda)\kappa+\lambda<\gamma/5 .
\end{equation}
For a unit vector $u\in\R^p$ let $S_uy=y-2\ip uy u$ be the reflection in $u^\perp$. Choose an integer $q_0$ with $\sin(\pi/(2q_0))\le\kappa$; put $\phi=\pi/(2q_0)$.

Fix $k\in[L]$, and number the $2d$ coordinates of blocks $k,0$ in circle order as positions $1,\dots,2d$. For two consecutive positions $i<j$ put $a=(e_i-e_j)/\sqrt2$ and $u=e\cos\phi+a\sin\phi$. Left-multiplying alternately by $S_e$ and $S_u$, $2q_0$ times in all, multiplies by $(S_uS_e)^{q_0}$; this rotates the plane spanned by $e,a$ by $\pi$, so it swaps the two entries at positions $i,j$, changes the sign of the extra coordinate, and fixes everything else. Performing such swaps at positions $(2d-1,2d),(2d-2,2d-1),\dots,(1,2)$ moves the last entry of the circle to the front; doing this $d$ times exchanges blocks $k$ and $0$. Record the matrix after each single reflection. This gives a list of orthogonal matrices from $I$ to a matrix $Q_k^*$ that exchanges blocks $k$ and $0$, changes at most the sign of the extra coordinate, and fixes all other blocks. Append one dummy step that leaves $Q^*_k$ unchanged, and then the same reflections in reverse order, which returns to $I$. This is the \emph{$k$-th list}.

Concatenate the lists for $k=1,\dots,L$, identifying the final $I$ of each list with the initial $I$ of the next. This gives a sequence of \emph{operations} (single reflections and the $L$ dummies), whose number does not depend on $M$. Give them strictly increasing exponents in $(1/50,1/4)$, and to the operation with exponent $\alpha$ the \emph{threshold} $\lceil M^\alpha\rceil$. For large $M$ each threshold exceeds four times the previous one, and all are below $h$. Let $r_k$ be the threshold of the $k$-th dummy. For $0\le s\le h$ let
\[
F(s)=\text{the product, in order, of all operations of threshold at most } s .
\]
Thus $F(0)=F(h)=I$, consecutive values $F(s-1),F(s)$ are equal or differ by one reflection applied on the left, and $F(r_k-1)=F(r_k)=Q_k^*$. \Cref{fig:thresholds} shows the schedule.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,note/.style={font=\footnotesize,text=black!70}]
\draw[->] (0,0)--(11.2,0) node[right] {$s$};
\node[note,below] at (0,0) {$0$};
\node[note,below] at (10.8,0) {$h$};
\draw[thick,teal!60!black] (0.4,0)--(1.6,1.1)--(2.6,1.1)--(3.8,0);
\draw[thick,teal!60!black] (4.2,0)--(5.4,1.1)--(6.4,1.1)--(7.6,0);
\draw[dashed,red!60!black] (2.1,0)--(2.1,1.45) node[above] {$Q_1^*$};
\draw[dashed,red!60!black] (5.9,0)--(5.9,1.45) node[above] {$Q_2^*$};
\node[note,below,text=red!60!black] at (2.1,0) {$r_1$};
\node[note,below,text=red!60!black] at (5.9,0) {$r_2$};
\node[note] at (1.0,0.85) {out};
\node[note] at (3.2,0.85) {back};
\node[note] at (4.8,0.85) {out};
\node[note] at (7.0,0.85) {back};
\node at (8.9,0.45) {$\cdots$};
\node[note,below] at (0.4,0) {$I$};
\node[note,below] at (4.0,0) {$I$};
\node[note,below] at (7.8,0) {$I$};
\node[note,align=center] at (5.5,-1.0) {$F(s)$ = product of all operations with threshold $\le s$; every operation is a single reflection,\\ except the dummy at $r_k$, which leaves $Q_k^*$ unchanged};
\end{tikzpicture}
\caption{The matrices $F(s)$ along the thresholds. The $k$-th list goes out from $I$ to the exchange $Q_k^*$ of blocks $k,0$ and back to $I$. The coordinate of test $k$ changes (\cref{lem:coset-change}) exactly at the threshold $r_k$ of the dummy step, while the matrix sits at $Q_k^*$. So if $r_k$ is near for some $D$, all matrices in \eqref{eq:W-transform} off $\cE_D$ equal $Q_k^*$, and test $k$ cannot win at both ends of an edge.}
\label{fig:thresholds}
\end{figure}

\paragraph{Step 3. Selectors and moves.}
Let $\cI=\prod_{\ell=1}^M[q_\ell]$; its elements are \emph{selectors}. A \emph{move} is a tuple $J=(J_1,\dots,J_M)$ with $J_\ell\subseteq[q_\ell]$ and $|J_\ell|\le\delta q_\ell$; let $\cJ$ be the (finite) set of moves. For $i\in\cI$ put
\[
D_J(i)=\{\ell\in[M]:i_\ell\in J_\ell\}.
\]
We say that $J$ \emph{hits} $i$ at the positions in $D_J(i)$, and that $J$ \emph{hits} $i$ if $D_J(i)\ne\emptyset$. Let $\cT$ be the family of $h$-element subsets of $[M]$. For $T=\{\ell_1<\dots<\ell_h\}\in\cT$ write $T_j=\{\ell_1,\dots,\ell_j\}$, and $i_T$ for the restriction of $i$ to $T$.

\paragraph{Step 4. The label group and edge types.}
Each move $J$ has $R$ \emph{types} $(J,c)$, $c\in[R]$. Give each type its own block $E_{J,c}$ of $m_0$ symbols, the blocks being pairwise disjoint, and let $E$ be their union. Let $\Gamma$ be a finite group generated by involutions indexed by $E$ as in \cref{lem:group}. For $A\subseteq E$ let $\Gamma[A]$ be the subgroup generated by the generators in $A$, and put $\Gamma_{J,c}=\Gamma[E_{J,c}]$. The \emph{labels} are the elements of $\Gamma$.

\paragraph{Step 5. Coordinates, the row Gaussian $X$, and the tests.}
For $\xi=(k,T,a)$ with $k\in[L]$, $T\in\cT$ and $a\in\prod_{\ell\in T}[q_\ell]$, let
\[
A_\xi=\bigcup\big\{E_{J,c}:\ |\{\ell\in T:a_\ell\in J_\ell\}|<r_k\big\},\qquad P_\xi=\Gamma[A_\xi].
\]
The \emph{coordinate set} is
\[
\Omega=\{(\xi,C):\ C\text{ a left coset of }P_\xi\text{ in }\Gamma\}.
\]
\textbf{The row Gaussian} is a vector $X=(X_u)_{u\in\Omega}\in\R^\Omega$ of independent standard normal variables. For $k\in[L]$, a selector $i$ and a label $g$, the \emph{$k$-th test sum} is
\begin{equation}\label{eq:Zk}
Z_k(X,i,g)=\frac1{\sqrt{\Tn}}\sum_{T\in\cT}X_{(k,T,i_T),\,gP_{k,T,i_T}} .
\end{equation}
For fixed $k,i,g$ the $\Tn$ coordinates in this sum are distinct (the index records $T$), so $Z_k(X,i,g)$ is standard normal. The label $g$ decides which coset, hence which coordinate, is read for each $T$.

\paragraph{Step 6. Arrays, the column Gaussians $Y_T$, and the column vector $W$.}
Fix a finite \emph{matrix alphabet} $\cA$ and a map $P:\cA\to\Oset(p)$ as in \cref{lem:alphabet}, with accuracy $\omega_\cA=\Tn^{-3}$: for every orthogonal $Q$ with $Q^2=I$ there is an involution $\sigma_Q$ of $\cA$ with $\|P(\sigma_Q(a))-QP(a)\|\le2\omega_\cA$ for all $a\in\cA$.

An \emph{array} $w$ consists of
\begin{itemize}[itemsep=1pt]
\item signs $\eps_{\ell,c}\in\{-1,1\}$ for $\ell\in[M]$, $c\in[q_\ell]$, and
\item letters $w_{T,j,a}\in\cA$ for $T\in\cT$, $j\in[h]$ and $a\in\prod_{\ell\in T_j}[q_\ell]$.
\end{itemize}
Let $\cW$ be the set of all arrays.

\textbf{The column Gaussians} are vectors $Y_T\in\R^p$, $T\in\cT$. They are a fixed realisation of independent standard Gaussian vectors in $\R^p$, chosen once for all columns, with
\begin{equation}\label{eq:YT-bound}
\sum_{T\in\cT}\|Y_T\|\le\Tn^2,
\end{equation}
and such that the density bound of \cref{lem:density} holds.

For an array $w$, a selector $i$ and $T\in\cT$ form the products
\begin{equation}\label{eq:UT}
U_0=I,\qquad U_j=U_{j-1}\,P\big(w_{T,j,\,i_{T_j}}\big)\ (1\le j\le h),\qquad v_T(w,i)=U_hY_T,
\end{equation}
so $v_T(w,i)$ depends on $i$ only through $i_T$. The \emph{column vector}, the sign and the test index are
\[
W(w,i)=\frac1{\sqrt{\Tn}}\sum_{T\in\cT}v_T(w,i)\in\R^p,\qquad b_0(w,i)=\frac1{\sqrt M}\sum_{\ell=1}^M\eps_{\ell,i_\ell},\qquad b(w,i)=\sgn b_0(w,i),
\]
with $\sgn0=1$, and $t(w,i)=\chi(W(w,i))\in\{0,1,\dots,L\}$.

\paragraph{Step 7. The array permutations $\cR_J$.}
For a move $J$ define $w'=\cR_Jw$ as follows.
\begin{itemize}[itemsep=1pt]
\item $\eps'_{\ell,c}=-\eps_{\ell,c}$ if $c\notin J_\ell$, and $\eps'_{\ell,c}=\eps_{\ell,c}$ if $c\in J_\ell$.
\item Consider a letter $w_{T,j,a}$, and let $\ell_j$ be the largest element of $T_j$. If $a_{\ell_j}\in J_{\ell_j}$ the letter is unchanged. Otherwise let $u=|\{\ell\in T_j:a_\ell\notin J_\ell\}|\ (\ge1)$, let $U_{j-1}=P(w_{T,1,a|T_1})\cdots P(w_{T,j-1,a|T_{j-1}})$ be computed from the \emph{original} letters, and put
\begin{equation}\label{eq:Qletter}
Q=U_{j-1}^{-1}\,F(h-u+1)^{-1}F(h-u)\,U_{j-1},\qquad w'_{T,j,a}=\sigma_Q(w_{T,j,a}).
\end{equation}
\end{itemize}
Since $F(h-u+1)$ and $F(h-u)$ are equal or differ by one reflection on the left, $Q$ is an orthogonal involution. The point (\cref{lem:RJ}) is that $\cR_J$ multiplies each summand $v_T(w,i)$, approximately, by $F(|T\cap D_J(i)|)$, simultaneously for all selectors $i$.

\paragraph{Step 8. Admissibility and the cross-neighbourhoods.}
Put $\eta=\min\{\tau,\lambda\}/20$. For $D\subseteq[M]$ put $\mu_D=h|D|/M$, and call a threshold $\theta$ (of any operation in Step 2) \emph{low} for $D$ if $\mu_D>2\theta$, \emph{high} if $\mu_D<\theta/2$, and \emph{near} otherwise. Let $\cE_D$ be the set of $T\in\cT$ such that $|T\cap D|$ is smaller than some low threshold or at least some high threshold. For $\Delta\subseteq[M]$ let $\cT_\Delta=\{T\in\cT:T\cap\Delta\neq\emptyset\}$. For $\cU\subseteq\cT$ write $Z_k[\cU]$, $W[\cU]$ for the sums \eqref{eq:Zk} and $W$ restricted to $T\in\cU$, still divided by $\sqrt{\Tn}$, and
\[
W_D[\cU]=\frac1{\sqrt{\Tn}}\sum_{T\in\cU}F(|T\cap D|)\,v_T(w,i).
\]
A pair $(i,X)$, $(g,w)$ is \emph{admissible} if the following hold for all $k\in[L]$, all $D\subseteq[M]$, and all $\Delta\subseteq[M]$ with $|\Delta|\le K$ (including $\Delta=\emptyset$):
\begin{enumerate}[label=(A\arabic*),itemsep=1pt]
\item $W(w,i)\in\cG$, $|b_0(w,i)|>\tau$, and $|Z_k(X,i,g)|>\tau$;
\item $\|W[\cT_\Delta]\|\le\eta$ and $|Z_k[\cT_\Delta]|\le\eta$;
\item $\|W[\cE_D]\|\le\eta$ and $\|W_D[\cE_D]\|\le\eta$;
\item $|Z_k[\{T:|T\cap D|\ge r_k\}]|\le\eta$ if $r_k$ is high for $D$, and $|Z_k[\{T:|T\cap D|<r_k,\ T\cap\Delta=\emptyset\}]|\le\eta$ if $r_k$ is low for $D$.
\end{enumerate}
The \emph{columns} are the elements of $V=\Gamma\times\cW$; the column $(g,w)$ has label $g$. The \emph{unmasked neighbourhood} of $(i,X)$ is
\begin{equation}\label{eq:unmasked}
\cN(i,X)=\{(g,w)\in V:\ \text{the pair is admissible},\ t(w,i)\ne0,\ b(w,i)\,Z_{t(w,i)}(X,i,g)>\tau\},
\end{equation}
and for a mask $S\subseteq\Gamma$ the \emph{neighbourhood} is $\cN(i,X,S)=\{(g,w)\in\cN(i,X):g\in S\}$. Deleting one label from $S$ removes from $\cN(i,X,S)$ every column with that label.

\paragraph{Step 9. The column graph $H$.}
An \emph{edge of type $(J,c)$} joins columns $x=(g,w)$ and $y=(g',w')$ with
\begin{equation}\label{eq:edge-rule}
g'\in g\Gamma_{J,c},\quad g'\ne g,\qquad\text{and}\qquad w'=\cR_Jw\ \text{ or }\ w=\cR_Jw' .
\end{equation}
Two columns with different labels admit at most one type (\cref{lem:group}). We write $J(xy)$ for the move of an edge $xy$.

\emph{A symmetric random step.} Fix the $q_\ell$ by \cref{lem:moves-in-families} with $b_*=\rho/4$, so the set $\cJ$ of moves is fixed, independently of $R$ and $m_0$. On $V=\Gamma\times\cW$ consider the following step from $x=(g,w)$: choose $J\in\cJ$ and $c\in[R]$ uniformly and independently, choose $g'$ uniformly in $g\Gamma_{J,c}$, and independently let $w'$ be $\cR_Jw$ or $\cR_J^{-1}w$ with probability $1/2$ each. Here $g'=g$ is allowed. Let $P_{J,c}(x,y)$ be the probability of choosing the type $(J,c)$ and ending at $y$, and $P(x,y)=\sum_{J,c}P_{J,c}(x,y)$. Each $P_{J,c}$ is symmetric, since the coset is the same at both ends and $\cR_J,\cR_J^{-1}$ are inverse. There are no loops, by \cref{lem:RJ}, and $\sum_{J,y}P_{J,c}(x,y)=1/R$ for each $c$.

Set $\gamma_0=\rho/(4|\cJ|)$ and $\ell_0=\rho\gamma_0/(4|\cJ|)$, as in \cref{lem:step-mixes}. Choose $D_0$ with $D_0\ell_0/4>\log 2+1$, then $R>\max\{2,D_0\}$ with $D_0^2/(2R)<\rho/4$, and $m_0$ with $1/(m_0+1)<\ell_0/2$. The latter can also be chosen large enough that $e^{-|V|}<1/4$. These choices specify the group in Step 4. For every unordered pair $x,y$ with different labels and each type $(J,c)$, independently put an edge of that type with probability $D_0P_{J,c}(x,y)$. Call two distinct edges at a vertex a conflict when their types have the same $c$. Choose a sampled graph in which every subset of at least $\rho|V|$ vertices spans an edge and at most $\rho|V|$ vertices have a conflict. Delete all edges incident to the vertices with a conflict. The remaining graph is $H$. The existence of such a choice, and the bound $\alpha(H)\le 2\rho|V|$, follow from \cref{prop:column-graph}.

For an edge from $x=(g,w)$ to $y=(g',w')$ we define the set of \emph{changed coordinates at $y$},
\[
\Lambda(x,y)=\{(\xi,g'P_\xi)\in\Omega:\ gP_\xi\ne g'P_\xi\}.
\]
\subsection{Profiles and compatibility}\label{subsec:compatibility}
A \emph{profile} is a triple $(i,X,S)$ of a uniform selector $i$, a row Gaussian $X$, and a mask $S\subseteq\Gamma$ containing each label independently with probability $\nu$, the three being independent. A random profile gives a random subset $\cN(i,X,S)$ of $V$; this is the \emph{neighbourhood distribution}.

A \emph{cherry} $(x;y,z)$ is a triple of distinct vertices with $xy$ and $xz$ edges; $x$ is its \emph{centre} and $y,z$ its \emph{leaves}. Two sets $U,U'\subseteq V$ are \emph{compatible} if $H$ has no cherry whose leaves lie in $U\cap U'$ and whose centre lies in $U\cup U'$. Such a cherry is a \emph{witness} (to incompatibility). A set may be compatible with itself.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0,v/.style={circle,fill=black,inner sep=1.5pt}]
\node[v,label=left:{$b$}] (b) at (0,2) {};
\node[v,label=left:{$a$}] (a) at (0,1) {};
\node[v,label=left:{$b'$}] (bb) at (0,0) {};
\node[v,label=right:{$y$}] (y) at (3,2) {};
\node[v,label=right:{$x$}] (x) at (3,1) {};
\node[v,label=right:{$z$}] (z) at (3,0) {};
\draw[very thick] (b)--(a)--(bb) (y)--(x)--(z);
\foreach \s/\t in {a/y,a/z,b/x,b/y,b/z,bb/x,bb/y,bb/z} \draw[gray] (\s)--(\t);
\node at (0,-0.6) {rows}; \node at (3,-0.6) {columns};
\end{tikzpicture}
\caption{An octahedron split into a row cherry $(a;b,b')$ and a column cherry $(x;y,z)$. For the row edge $ab$: the leaf row $b$ sees $x,y,z$, and the centre row $a$ sees the leaves $y,z$. This is a witness.}
\label{fig:witness}
\end{figure}

\subsection{Definition of the extremal graph}\label{subsec:extremal-graph}

\begin{definition}
Let $K$ be a graph and $s\ge1$ an integer. An \emph{$s$-fold matching lift} of $K$ replaces each vertex $u$ by a \emph{fibre} $\Phi_u$ of $s$ new vertices and each edge $uv$ by a perfect matching between $\Phi_u$ and $\Phi_v$; there are no other edges. In a \emph{random} lift the matchings are independent and uniform. A vertex of $\Phi_u$ \emph{lies over} $u$.
\end{definition}

A vertex has at most one neighbour in each fibre. Hence the two leaves of a cherry in a lift (or in a subgraph of a lift) lie over two \emph{distinct} vertices of $K$, both adjacent to the vertex below the centre: \emph{cherries project to cherries}.

The use of masks and matching lifts is inspired by Jordan~\cite{Jordan}. Let $\mathcal U_0$ be the family of subsets $U\subseteq V$ with positive probability $p_U=\P(\cN(i,X,S)=U)$.

\paragraph{The row graph.} Fix an integer $c_0>1/\rho$. Form a weighted graph with vertices $(U,j)$ for $U\in\mathcal U_0$ and $j\in[c_0]$, each of weight $p_U/c_0$. Join two distinct vertices precisely when their attached sets are compatible. Approximate the weights by nonnegative rationals with common denominator $Q_0$ and sum $1$, with total absolute error less than $\rho$. Replace each vertex of weight $a/Q_0$ by $a$ independent copies, joining all pairs of copies over edges of the weighted graph. This produces the row graph $F_0$ on $Q_0$ vertices. Write $U_f$ for the set attached to each $f\in V(F_0)$.

\paragraph{Vertices.} Given sufficiently large $n$, take $N$ to be the largest multiple of $|V(F_0)|\,|V|$ with $2N\le n$. Put $s_F=N/|V(F_0)|$ and $s_H=N/|V|$. The vertex set of $G$ is the disjoint union
\[
  \bigl(V(F_0)\times[s_F]\bigr)
  \;\dot\cup\;
  \bigl(V\times[s_H]\bigr)
  \;\dot\cup\; I_n,
\]
where $I_n$ is a set of $n-2N$ isolated vertices. The first two parts are called the rows and columns.

\paragraph{Edges within the parts.} On the rows take a random $s_F$-fold matching lift of $F_0$, and on the columns a random $s_H$-fold matching lift of $H$. In each lift of a graph $B$ with $s$ copies per vertex, choose a realisation with at most $4|V(B)|^4$ triangles and $4$-cycles in total and independence number at most $2\sqrt{3\rho}\,s|V(B)|$. Delete all edges incident to one vertex from each of its triangles and $4$-cycles. Such suitable lifts exist by the proof of \cref{lem:lift}, once (G1)--(G3) below have been verified.

\paragraph{Edges across the parts.} For every row $(f,a)$ and every column $(x,b)$, put the edge $(f,a)(x,b)$ if and only if $x\in U_f$. There are no other edges. This completes the definition of $G$.

\paragraph{What has to be proved.}
\begin{enumerate}[label=(G\arabic*),itemsep=1pt]
\item $\alpha(H)\le2\rho|V|$ (\cref{prop:column-graph});
\item the mean cross density $\E|\cN(i,X,S)|/|V|$ is at least $1/2-\rho$ (\cref{lem:density});
\item every family of neighbourhoods of probability at least $\rho$ contains two compatible ones, possibly the same one twice (\cref{prop:compatible}).
\end{enumerate}
\Cref{prop:reduction} turns (G1)--(G3) into the graphs of \cref{thm:main}. (G3) is the heart of the matter. \Cref{prop:compatible} derives it from three properties (C1)--(C3) of the column graph and the tests: (C1) and (C2) come from the group (\cref{lem:C1C2}), and (C3) from the arrays and the sliding windows (\cref{prop:C3}).

\section{Auxiliary lemmas and propositions}\label{sec:statements}
The following statements justify the construction. Their proofs are given in
\cref{sec:oct,sec:lifts,sec:reduction,sec:tools,sec:profiles,sec:group,sec:windows,sec:arrays,sec:C3,sec:column}
and \cref{app:group}.

\subsection{Combinatorial reduction}

\begin{lemma}\label[lemma]{lem:four}
Any four vertices of $\Oct$ contain a triangle or a $4$-cycle of $\Oct$.
\end{lemma}

\begin{lemma}\label[lemma]{lem:split}
Let $S\subseteq V(\Oct)$ with $|S|=3$, and suppose that neither $S$ nor its complement contains a triangle of $\Oct$. Then there are distinct indices $i,j,k$ and vertices $x\in P_j$, $y\in P_j\setminus\{x\}$ with $S=P_i\cup\{x\}$ and $V(\Oct)\setminus S=P_k\cup\{y\}$.
\end{lemma}

\begin{lemma}\label[lemma]{lem:oct-free}
Let $G$ be a graph whose vertex set is split into rows and columns, such that neither part spans a triangle or a $4$-cycle. Suppose that for every edge $xu$ between two rows, the column neighbourhoods $N(x)$ and $N(u)$ are compatible in the following sense: there is no cherry $(y;w,z)$ of columns with $w,z\in N(x)\cap N(u)$ and $y\in N(x)\cup N(u)$. Then $G$ is $\Oct$-free.
\end{lemma}

\begin{lemma}[Weighted Tur\'an inequality]\label[lemma]{lem:wturan}
For a graph $K$ and reals $x_v\ge0$,
\[
\sum_vx_v^2+2\sum_{uv\in E(K)}x_ux_v\ \ge\ \frac{(\sum_vx_v)^2}{\alpha(K)} .
\]
\end{lemma}

\begin{lemma}[Lifts]\label[lemma]{lem:lift}
Let $K$ be a graph on $n_K$ vertices with $\alpha(K)\le r\,n_K$, where $0<r\le1/4$. For every integer $s\ge1$ there is a graph $K'$ on the $s n_K$ vertices of $s$-fold fibres over $V(K)$ such that
\begin{enumerate}[label=(\roman*)]
\item every edge of $K'$ lies over an edge of $K$, and between any two fibres the edges form a (partial) matching;
\item $K'$ contains no triangle and no $4$-cycle;
\item $\alpha(K')\le2\sqrt r\,s\,n_K+4n_K^4$.
\end{enumerate}
\end{lemma}

\begin{proposition}\label[proposition]{prop:reduction}
Let $0<\rho<1/12$. Suppose $H$ is a nonempty finite graph and $\cN$ a random subset of $V(H)$ such that
\begin{enumerate}[label=(G\arabic*)]
\item $\alpha(H)\le2\rho|V(H)|$;
\item $\E|\cN|/|V(H)|\ge1/2-\rho$;
\item every family of subsets of $V(H)$ of probability at least $\rho$ under the law of $\cN$ contains two compatible sets, possibly the same set twice.
\end{enumerate}
Then for all sufficiently large $n$ there is an $\Oct$-free graph $G$ on $n$ vertices with
\[
\alpha(G)\le\big(2\sqrt{3\rho}+o(1)\big)n,\qquad e(G)\ge\Big(\frac18-\frac\rho2-o(1)\Big)n^2 .
\]
\end{proposition}

\subsection{Probabilistic tools}

\begin{lemma}[Central binomial atoms]\label[lemma]{lem:atoms}
Let $b_0$ be the sum of $M$ independent uniform signs divided by $\sqrt M$. Every atom of $b_0$ has probability at most $\sqrt{2/M}$. Hence $\P(|b_0|\le\tau)\le(\tau\sqrt M+1)\sqrt{2/M}\le2\tau+\sqrt{2/M}$.
\end{lemma}

\begin{lemma}[Gaussian concentration]\label[lemma]{lem:gauss-conc}
Let $F\subseteq\R^s$ have standard Gaussian measure at least $a>0$. With probability at least $9/10$ a standard Gaussian vector $V$ lies within distance
\[
C_a=\frac{10\pi}{\sqrt{8a}}+1
\]
of some point of $F$. The constant does not depend on $s$.
\end{lemma}

\begin{lemma}[Hypergeometric tails]\label[lemma]{lem:hypergeo}
Let $D\subseteq[M]$, $T$ a uniform $h$-subset of $[M]$, and $\mu_D=h|D|/M$. Then $\E e^{u|T\cap D|}\le\exp(\mu_D(e^u-1))$ for every real $u$. Consequently, for $r>0$,
\[
\P(|T\cap D|\ge r)\le e^{-(\log2-1/2)r}\ \text{ if }\mu_D<r/2,\qquad \P(|T\cap D|<r)\le e^{-(1-\log2)r}\ \text{ if }\mu_D>2r .
\]
\end{lemma}

\begin{lemma}[Two nearly complementary words]\label[lemma]{lem:words}
Given $b>0$ and $0<\delta<1/2$, for all sufficiently large $q$ every family of at least $b2^q$ binary words of length $q$ contains two words that agree in at most $\delta q$ positions.
\end{lemma}

\subsection{Compatibility of neighbourhoods}\label{subsec:abstract-conditions}

For the following abstract criterion $H$ is any graph on a set $V$ of columns, each column $x$ has a label $g_x\in\Gamma$, each edge $xy$ has a move $J(xy)$, and $(i,X)\mapsto\cN(i,X)\subseteq V$ is any measurable rule; masked neighbourhoods are defined as in Step 8. Here $\Omega$ is any finite index set and $X$ a standard Gaussian vector in $\R^\Omega$. For each ordered adjacent pair $(x,y)$ let $\Lambda(x,y)\subseteq\Omega$ (in our construction: the coordinates read at $y$ that change along $xy$). Fix $K\in\N$ and $\tau>0$. We assume:
\begin{enumerate}[label=(C\arabic*)]
\item In every cherry $(x;y,z)$ the three labels are distinct, and the ordered pair $(g_y,g_z)$ determines $g_x$ and the moves $J(xy)$, $J(xz)$.
\item The rectangles $\Lambda(x,y)\times\Lambda(x,z)\subseteq\Omega\times\Omega$ of ordered cherries $(x;y,z)$ with different ordered label triples $(g_x,g_y,g_z)$ are disjoint.
\item Let $i,j$ be selectors differing in at most $K$ positions, let $X,X'\in\R^\Omega$, and let $xy$ be an edge with $x,y\in\cN(i,X)$ and $y\in\cN(j,X')$. Then $J(xy)$ hits both $i$ and $j$, and
\begin{equation}\label{eq:C3}
\sum_{u\in\Lambda(x,y)}(X_u+X'_u)^2>\tau^2 .
\end{equation}
\end{enumerate}
In (C1) and (C2) the order of the leaves is part of the data. (C3) is assumed for all pairs, so the roles of $(i,X)$ and $(j,X')$ may be exchanged.

\begin{lemma}[Few witnesses]\label[lemma]{lem:bounded-witnesses}
Assume (C2) and (C3). Let $i,j$ differ in at most $K$ positions, and let $\|X+X'\|\le2C$. The witnesses for $\cN(i,X)$ and $\cN(j,X')$ have at most $B_0=\lceil(2C/\tau)^4\rceil$ distinct ordered label triples. Each move of each such witness hits both $i$ and $j$.
\end{lemma}

\begin{lemma}[Omitting labels]\label[lemma]{lem:omit}
Let $\cM$ be a family of masks of probability at least $a\in(0,1)$ (each label kept with probability $\nu$). For every integer $B_0\ge1$ there is a set $U\subseteq\Gamma$ with
\[
|U|\le B_1=B_0\Big\lceil\frac{\log a}{\log(1-(1-\nu)^{B_0})}\Big\rceil
\]
such that every set of at most $B_0$ labels outside $U$ is disjoint from some member of $\cM$.
\end{lemma}

\begin{proposition}\label[proposition]{prop:compatible}
Fix $0<\rho,\nu<1$ and $\tau>0$. There is an integer $K=K(\rho,\nu,\tau)$ such that for every $M>K$ and every sufficiently small $\delta=\delta(M,\rho,\nu,\tau)>0$ the following holds, for any choice of alphabets $q_\ell$ and of $H$, labels, moves and $\cN$ satisfying (C1)--(C3). Every measurable family of profiles of probability at least $\rho$ contains two profiles whose neighbourhoods $\cN(i,X,S)$ are compatible. The two profiles may coincide.
\end{proposition}

\subsection{The label group}

\begin{lemma}[Group without short coset cycles]\label[lemma]{lem:group}
For every finite set $E$ there is a finite group $\Gamma$ with distinct generators of order two indexed by $E$ such that
\begin{enumerate}[label=(\roman*)]
\item different subsets of $E$ generate different subgroups, and
\item there is no cyclic sequence $g_1,\dots,g_l$ of elements of $\Gamma$, $2\le l\le6$, with sets $A_1,\dots,A_l\subseteq E$ satisfying, for all $j$ (indices mod $l$),
\begin{equation}\label{eq:no-coset-cycle}
g_j\ne g_{j+1},\qquad g_{j+1}\in g_j\Gamma[A_j],\qquad A_j\cap A_{j+1}=\emptyset .
\end{equation}
\end{enumerate}
Non-consecutive elements of the sequence may coincide.
\end{lemma}

\begin{lemma}[Which coordinates change]\label[lemma]{lem:coset-change}
Let $xy$ be an edge of type $(J,c)$ from $x=(g,w)$ to $y=(g',w')$, let $\xi=(k,T,a)$, and put $D=\{\ell\in T:a_\ell\in J_\ell\}$. Then
\[
gP_\xi\ne g'P_\xi\iff|D|\ge r_k .
\]
Moreover, if $gP_\xi\ne g'P_\xi$ then $A_\xi\cap E_{J,c}=\emptyset$.
\end{lemma}

\begin{lemma}\label[lemma]{lem:C1C2}
Every graph on $V$ whose edges have types as in \eqref{eq:edge-rule}, with distinct types at each vertex, satisfies (C1) and (C2) for the sets $\Lambda(x,y)$.
\end{lemma}

\subsection{Sliding windows and arrays}

\begin{lemma}[The good set]\label[lemma]{lem:good-set}
There is $\gamma>0$, depending only on $\beta,\tau,L$, such that for all sufficiently large $d$ the set $\cG$ of Step 1 has standard Gaussian measure greater than $1-\tau$. For a standard Gaussian vector $V$ in $\R^p$ the index $\chi(V)$ is uniform on $\{0,1,\dots,L\}$.
\end{lemma}

\begin{lemma}[Stability of the index]\label[lemma]{lem:exchange}
Let $k\in[L]$ and let $Q,Q'$ be two consecutive matrices of the $k$-th list (possibly $Q=Q'$). Let $y,y'\in\cG$ and suppose
\begin{equation}\label{eq:perturbed}
y=\sum_iv_i,\qquad y'=\sum_iU_iv_i+z,\qquad U_i\in\{Q,Q'\},\qquad\|z\|\le\lambda,
\end{equation}
for finitely many vectors $v_i$. If $\chi(y)$ and $\chi(y')$ are both nonzero, they are equal. If moreover every $U_i=Q_k^*$, this common index differs from $k$. Finally, any two vectors of $\cG$ at distance at most $\lambda$ have the same index.
\end{lemma}

\begin{lemma}[Matrix alphabet]\label[lemma]{lem:alphabet}
Given $p\ge1$ and $\omega>0$, there is a finite alphabet $\cA$ and a map $P:\cA\to\Oset(p)$ such that for every orthogonal $Q$ with $Q^2=I$ there is an involution $\sigma_Q$ of $\cA$ (possibly the identity) with
\[
\|P(\sigma_Q(a))-QP(a)\|\le2\omega\qquad(a\in\cA).
\]
\end{lemma}

\begin{lemma}[What $\cR_J$ does]\label[lemma]{lem:RJ}
$\cR_J$ is a permutation of $\cW$ without fixed points. For a selector $i$, $D=D_J(i)$ and $w'=\cR_Jw$,
\begin{align}
|b_0(w',i)+b_0(w,i)|&\le2|D|/\sqrt M, \label{eq:b0-flip}\\
\Big\|W(w',i)-\frac1{\sqrt{\Tn}}\sum_{T\in\cT}F(|T\cap D|)\,v_T(w,i)\Big\|&\le2h\Tn^{-3/2}. \label{eq:W-transform}
\end{align}
\end{lemma}

\begin{lemma}[Exceptional sets are small]\label[lemma]{lem:exceptional}
There is $c>0$ such that for all sufficiently large $M$ and every $D\subseteq[M]$, $|\cE_D|/\Tn\le\exp(-cM^{1/50})$.
\end{lemma}

\subsection{Density and the column graph}

\begin{lemma}[Cross density, (G2)]\label[lemma]{lem:density}
There is a choice of the vectors $Y_T$ satisfying \eqref{eq:YT-bound} such that
\[
\frac{\E_{i,X,S}|\cN(i,X,S)|}{|V|}\ge\nu\Big(\frac{L}{2(L+1)}-(L+4)\tau-o_M(1)\Big),
\]
where $o_M(1)\to0$ as $M\to\infty$, uniformly in all parameters chosen after $M$.
\end{lemma}

\begin{lemma}[Effect of a column edge]\label[lemma]{lem:edge-effect}
For all sufficiently large $M$:
\begin{enumerate}[label=(\roman*)]
\item If a column is in $\cN(i,X)$ and in $\cN(j,X')$, where $i,j$ differ in at most $K$ positions, then the two profiles use the same sign $b$ and the same test index $t$ at that column.
\item If $\cN(i,X)$ contains both ends of an edge of move $J$, then the test index chosen at either end has a threshold that is low for $D_J(i)$.
\end{enumerate}
\end{lemma}

\begin{proposition}[Property (C3)]\label[proposition]{prop:C3}
For all sufficiently large $M$, the unmasked neighbourhoods $\cN(i,X)$ satisfy (C3) for the changed-coordinate sets $\Lambda(x,y)$ defined in Step 9.
\end{proposition}

\begin{lemma}[Moves inside large families]\label[lemma]{lem:moves-in-families}
Fix $M$, $\delta$, the matrix alphabet and the lists of Step 2. For every $0<b_*\le1$ one can choose $q_1,\dots,q_M$ successively so that every family of arrays of relative size at least $b_*$ contains two arrays $w$ and $\cR_Jw$ for some move $J$.
\end{lemma}

\begin{lemma}\label[lemma]{lem:step-mixes}
There is $\ell_0>0$, depending only on $|\cJ|$ and $\rho$, such that for every $A\subseteq V$ with $|A|\ge\rho|V|$,
\[
\sum_{x,y\in A}P(x,y)\ge\ell_0|V| .
\]
\end{lemma}

\begin{proposition}[The column graph, (G1)]\label[proposition]{prop:column-graph}
For suitable $R\ge2$ and $m_0$ there is a simple graph $H$ on $V$ all of whose edges have a type as in \eqref{eq:edge-rule}, with distinct types at every vertex, and with $\alpha(H)\le2\rho|V|$.
\end{proposition}

\section{Two facts about the octahedron}\label{sec:oct}

\begin{proof}[Proof of \cref{lem:four}]
Four vertices meet the three classes in sizes $(2,1,1)$ or $(2,2,0)$ up to order. In the first case one vertex from each class gives a triangle. In the second case the two full classes $\{u,u'\}$, $\{w,w'\}$ give the $4$-cycle $u\,w\,u'\,w'$.
\end{proof}

\begin{proof}[Proof of \cref{lem:split}]
The triangles of $\Oct$ are the sets with one vertex in each class, so a set spans no triangle exactly when it misses a class. The complement of $S$ misses $P_i$ exactly when $S\supseteq P_i$. Hence $S$ contains a class $P_i$ and misses a class $P_k$, and its third vertex lies in the remaining class $P_j$.
\end{proof}

In the situation of \cref{lem:split}, $(x;u,v)$ with $P_i=\{u,v\}$ is a cherry in $S$, $(y;w,z)$ with $P_k=\{w,z\}$ is a cherry in the complement, and the edges between $S$ and its complement are all nine possible pairs except $xy$. In particular the leaf $u$ is adjacent to $y,w,z$, and the centre $x$ is adjacent to the leaves $w,z$ (\cref{fig:witness}).

\begin{proof}[Proof of \cref{lem:oct-free}]
By \cref{lem:four} a copy of $\Oct$ has at most three vertices in each part, hence exactly three. Neither triple spans a triangle, so by \cref{lem:split} the rows form a cherry $(x;u,v)$ and the columns a cherry $(y;w,z)$, with all cross pairs except $xy$ present. Then $w,z\in N(x)\cap N(u)$ and $y\in N(u)$, so $N(x)$ and $N(u)$ are not compatible across the row edge $xu$.
\end{proof}

\section{Random matching lifts}\label{sec:lifts}

We use the matching lifts defined in \cref{subsec:extremal-graph}; in particular, cherries project to cherries.

\begin{proof}[Proof of \cref{lem:wturan}]
If an edge $uv$ has $x_u,x_v>0$, move weight along it: replace $(x_u,x_v)$ by $(\lambda,x_u+x_v-\lambda)$. The left side is affine in $\lambda$, since the terms involving only $u,v$ sum to $(x_u+x_v)^2$. So one endpoint $\lambda\in\{0,x_u+x_v\}$ does not increase it, and the support shrinks. Repeat until the support is an independent set $I$. Then the left side is $\sum_{v\in I}x_v^2\ge(\sum x_v)^2/|I|$ by Cauchy--Schwarz.
\end{proof}

\begin{proof}[Proof of \cref{lem:lift}]
Take a random $s$-fold lift. \emph{Independence.} Fix a set $X$ of $\sigma sn_K$ vertices with $\sigma>2\sqrt r$, and let $x_v=|X\cap\Phi_v|/s$. For an edge $uv$, reveal the partners of the vertices of $X\cap\Phi_u$ one at a time. As long as all earlier partners avoided $X\cap\Phi_v$, the next one avoids it with probability at most $1-x_v$. Hence the matching over $uv$ has no edge inside $X$ with probability at most $e^{-sx_ux_v}$, and $X$ is independent with probability at most $\exp(-s\sum_{uv}x_ux_v)$. By \cref{lem:wturan} and $x_v^2\le x_v$,
\[
2\sum_{uv\in E(K)}x_ux_v\ge\frac{(\sigma n_K)^2}{rn_K}-\sigma n_K\ge n_K\cdot2\sqrt r\Big(\frac2{\sqrt r}-1\Big)\ge3n_K .
\]
A union bound over at most $2^{sn_K}$ sets gives failure probability at most $2^{sn_K}e^{-3sn_K/2}<1/2$.

\emph{Short cycles.} A $4$-cycle of the lift projects to a closed walk $p_1p_2p_3p_4$ of $K$ with $p_1\ne p_3$ and $p_2\ne p_4$ (a vertex has one neighbour per fibre), so to one of at most $n_K^4$ sequences. For each sequence and each of the $s^4$ choices of vertices over it, the four required edges lie in four independent matchings and each is present with probability $1/s$. So the expected number of $4$-cycles is at most $n_K^4$, and similarly the expected number of triangles is at most $n_K^3$. With probability at least $1/2$ there are at most $4n_K^4$ of them.

Fix a lift with both properties, and delete all edges at one vertex of each triangle and each $4$-cycle. This keeps (i), gives (ii), and adds at most $4n_K^4$ vertices to any independent set, giving (iii).
\end{proof}

\section{From a neighbourhood distribution to a graph}\label{sec:reduction}

\begin{proof}[Proof of \cref{prop:reduction}]
\emph{A weighted row graph.} Let $U$ run over the sets with $p_U=\P(\cN=U)>0$. Fix an integer $c_0>1/\rho$. Take $c_0$ copies of each $U$, each of weight $p_U/c_0$, and join two distinct copies exactly when their sets are compatible; copies of the same $U$ are joined if $U$ is compatible with itself. Let $I$ be an independent set. The sets $U$ with exactly one copy in $I$ contribute weight at most $1/c_0<\rho$. Let $\cF$ be the family of sets with at least two copies in $I$. If $\P(\cN\in\cF)\ge\rho$, (G3) gives compatible $U,U'\in\cF$; if $U\ne U'$ a copy of each lies in $I$, and if $U=U'$ two distinct copies of $U$ lie in $I$. Either way two vertices of $I$ are adjacent, a contradiction. So $\cF$ has weight less than $\rho$, and $I$ has weight less than $2\rho$.

\emph{Rounding.} Replace the weights by nonnegative rationals with a common denominator $Q_0$, summing to $1$, with total absolute error less than $\rho$. Replace a vertex of weight $a/Q_0$ by $a$ independent copies, joining all copies over each edge. Call the result $F_0$ and write $U_f$ for the set attached to $f\in V(F_0)$. An independent set of $F_0$ projects to an independent set of the weighted graph, whose weight changes by less than $\rho$; so $\alpha(F_0)\le3\rho\,v(F_0)$. Similarly
\[
\frac{1}{v(F_0)}\sum_{f\in V(F_0)}\frac{|U_f|}{|V(H)|}\ge\frac{\E|\cN|}{|V(H)|}-\rho\ge\frac12-2\rho .
\]
Every edge of $F_0$ joins vertices with compatible sets.

\emph{The graph.} Let $N$ be a multiple of $v(F_0)|V(H)|$. Apply \cref{lem:lift} with $r=3\rho<1/4$ to $F_0$ with $s=N/v(F_0)$, and to $H$ with $s=N/|V(H)|$; these are the rows and the columns. Join a row over $f$ to a column over $x$ exactly when $x\in U_f$. Each part is free of triangles and $4$-cycles. A row edge lies over an edge $ff'$ of $F_0$, and a column cherry projects to a cherry of $H$ (\cref{sec:lifts}); a witness for the row edge would project to a witness for $U_f,U_{f'}$. So \cref{lem:oct-free} applies. The number of cross edges is $N^2$ times the mean relative size of the $U_f$, at least $(1/2-2\rho)N^2$, and each part has independence number at most $2\sqrt{3\rho}N+O(1)$. For general $n$ take the largest admissible $N$ with $2N\le n$ and add $n-2N=O(1)$ isolated vertices.
\end{proof}

\section{Probabilistic tools}\label{sec:tools}

We use Markov's inequality, Cauchy--Schwarz and the union bound freely. A standard normal $\Xi$ satisfies $\E e^{u\Xi}=e^{u^2/2}$, so Markov's inequality with both signs of $u$ gives
\begin{equation}\label{eq:gauss-tail}
\P(|\Xi|\ge x)\le2e^{-x^2/2}\qquad(x\ge0).
\end{equation}
A vector of $\R^p$ with norm larger than $\eta$ has a coordinate larger than $\eta/\sqrt p$ in absolute value. If $v_T$, $T\in\cT$, are independent standard Gaussian vectors in $\R^p$ and $Q_T$ are fixed orthogonal matrices, then for every $\cU\subseteq\cT$ the vector $\Tn^{-1/2}\sum_{T\in\cU}Q_Tv_T$ is centred Gaussian with covariance $(|\cU|/\Tn)I$; in particular each of its coordinates is centred normal with variance $|\cU|/\Tn$. We use this repeatedly in \cref{sec:C3}.

\begin{proof}[Proof of \cref{lem:atoms}]
For $M=2j$ the largest atom is
\[
4^{-j}\binom{2j}j=\prod_{a=1}^j(1-\frac1{2a})\le\exp(-\tfrac12\sum_{a\le j}\tfrac1a)\le(j+1)^{-1/2}\le\sqrt{2/M}.
\] For $M=2j+1$ the last sign cannot increase the largest atom. The interval $[-\tau,\tau]$ contains at most $\tau\sqrt M+1$ possible values.
\end{proof}

\begin{proof}[Proof of \cref{lem:gauss-conc}]
First, $\Var f(V)\le\pi^2/8$ for every $1$-Lipschitz $f$. For smooth $f$ let $W$ be an independent copy of $V$ and $V_t=V\cos t+W\sin t$, $W_t=-V\sin t+W\cos t$. For each $t$ these are independent standard Gaussian vectors, and $\frac{d}{dt}f(V_t)=\ip{\nabla f(V_t)}{W_t}$. Hence, by Cauchy--Schwarz in $t$,
\[
2\Var f(V)=\E\big(f(W)-f(V)\big)^2\le\frac\pi2\int_0^{\pi/2}\E\ip{\nabla f(V_t)}{W_t}^2dt\le\frac{\pi^2}4,
\]
since conditionally on $V_t$ the inner product has second moment $\|\nabla f(V_t)\|^2\le1$. A general $1$-Lipschitz $f$ is the uniform limit of the smooth $1$-Lipschitz functions $f_b(x)=\E f(x+bW)$ as $b\to0$.

Let $f$ be the distance to $F$. It vanishes with probability at least $a$, so $a(\E f)^2\le\Var f\le\pi^2/8$, and $\E f\le\pi/\sqrt{8a}$. By Markov's inequality $f\le10\pi/\sqrt{8a}$ with probability at least $9/10$; the extra $1$ allows for an unattained infimum.
\end{proof}

\begin{proof}[Proof of \cref{lem:hypergeo}]
Give position $\ell$ the weight $x_\ell=e^{u\one_D(\ell)}$. Then $\E e^{u|T\cap D|}$ is the average over $h$-sets of the product of their weights. Replacing two weights $x,y$ by their average does not decrease this average: products using neither are unchanged, those using exactly one have unchanged sum, and $xy\le((x+y)/2)^2$. Repeated averaging of a largest and a smallest weight makes all weights tend to their mean $1+\frac{|D|}M(e^u-1)$. Hence $\E e^{u|T\cap D|}\le(1+\frac{|D|}M(e^u-1))^h\le\exp(\mu_D(e^u-1))$. For the tails use Markov's inequality with $u=\log2$ and $u=-\log2$.
\end{proof}

\begin{proof}[Proof of \cref{lem:words}]
Let $\mathsf B$ be the family and $\overline{\mathsf B}$ the set of bitwise complements of its members. Let $f(x)$ be the Hamming distance from $x$ to $\overline{\mathsf B}$. Reveal the bits of a uniform word one at a time and let $f_j$ be the conditional mean of $f$ given the first $j$ bits. Changing one bit changes $f$ by at most one, so $|f_j-f_{j-1}|\le1/2$, and the increments are orthogonal. Hence $\Var f\le q/4$. If no two members agreed in at most $\delta q$ positions, then $f>\delta q$ on $\mathsf B$, while $f=0$ on $\overline{\mathsf B}$. Both sets have measure at least $b$, so for independent uniform $x,y$ we would get $\Var f=\frac12\E(f(x)-f(y))^2\ge b^2\delta^2q^2$, which is impossible for large $q$.
\end{proof}

\section{Compatible profiles}\label{sec:profiles}

We work in the abstract setting and under the hypotheses (C1)--(C3) of \cref{subsec:abstract-conditions}.

\begin{proof}[Proof of \cref{lem:bounded-witnesses}]
Put $\Xi=X+X'$. Let $(x;y,z)$ be a witness: $y,z$ lie in both neighbourhoods and $x$ in at least one, say in $\cN(i,X)$ (otherwise exchange the roles). Applying (C3) to the edges $xy$ and $xz$ gives \eqref{eq:C3} for both, and multiplying,
\[
\sum_{(u,v)\in\Lambda(x,y)\times\Lambda(x,z)}\Xi_u^2\Xi_v^2>\tau^4 .
\]
Choose one witness for each ordered label triple. By (C2) their rectangles are disjoint, so the left sides add up to at most $\sum_{u,v}\Xi_u^2\Xi_v^2=\|\Xi\|^4\le(2C)^4$. The statement about hits is part of (C3).
\end{proof}

\begin{proof}[Proof of \cref{lem:omit}]
Take a maximal family of pairwise disjoint sets $A_1,\dots,A_{n_A}$, each of at most $B_0$ labels and each meeting every member of $\cM$. A random mask meets $A_j$ with probability $1-(1-\nu)^{|A_j|}\le1-(1-\nu)^{B_0}$, independently for disjoint sets, and every member of $\cM$ meets all $A_j$. So $a\le(1-(1-\nu)^{B_0})^{n_A}$, which bounds $n_A$. Let $U=\bigcup A_j$. A set of at most $B_0$ labels outside $U$ meeting every member of $\cM$ could be added to the family, contradicting maximality.
\end{proof}

\begin{proof}[Proof of \cref{prop:compatible}]
Put $a=\rho/4$, $C=C_a$ (\cref{lem:gauss-conc}), $B_0=\lceil(2C/\tau)^4\rceil$, $B_1$ as in \cref{lem:omit}, $K=2B_1^2$ and $\sigma=a/2$. Given $M>K$, use the choice of $\delta$ in \eqref{eq:delta-choice}.

\emph{Step 1: two nearly opposite Gaussians.} Let $\cF$ be a family of profiles of probability at least $\rho$. For a selector $i$ and $X\in\R^\Omega$ let $\cM(i,X)=\{S:(i,X,S)\in\cF\}$, and let
\[
F_i=\{X:\P_S(S\in\cM(i,X))\ge a\}.
\]
Call $i$ \emph{good} if $F_i$ has Gaussian measure at least $a$. For a bad $i$, the conditional probability of $\cF$ given $i$ is at most $\P(F_i)+a<2a$. If fewer than a fraction $a$ of selectors were good, we would get $\P(\cF)<a+2a<\rho$. For a good $i$, \cref{lem:gauss-conc} applied to $V$ and to $-V$ (also standard Gaussian) shows that with probability at least $4/5$ both $V$ and $-V$ lie within distance $C$ of $F_i$. Averaging over $V$, we can fix one vector $V$ and a set $\cI_0$ of at least a fraction $\sigma$ of all selectors such that for each $i\in\cI_0$ there are
\[
X_i,X'_i\in F_i\quad\text{with}\quad\|X_i-V\|\le C,\quad\|X'_i+V\|\le C .
\]
In particular $\|X_i+X'_j\|\le2C$ for all $i,j\in\cI_0$.

\emph{Step 2: exceptional labels.} For $i\in\cI_0$ apply \cref{lem:omit} to $\cM(i,X_i)$ and to $\cM(i,X'_i)$; this gives sets $U(i)$ and $U'(i)$ of at most $B_1$ labels. Let $i,j\in\cI_0$ differ in at most $K$ positions. By \cref{lem:bounded-witnesses} the witnesses for $\cN(i,X_i),\cN(j,X'_j)$ have at most $B_0$ ordered label triples. Masked neighbourhoods are subsets of unmasked ones, so every witness for $\cN(i,X_i,S),\cN(j,X'_j,S')$ has one of these triples. Deleting one leaf label of a triple from one of the masks removes all witnesses with that triple, and deleting labels never creates witnesses. Assign to each triple a leaf label outside $U(i)$, to be deleted from the first mask, or a leaf label outside $U'(j)$, to be deleted from the second. This is possible unless both leaf labels lie in $U(i)\cap U'(j)$. Each mask then has at most $B_0$ labels to delete, all outside its exceptional set, so \cref{lem:omit} provides $S\in\cM(i,X_i)$ and $S'\in\cM(j,X'_j)$ avoiding them. The profiles $(i,X_i,S),(j,X'_j,S')$ lie in $\cF$ and are compatible.

It remains to choose $i,j\in\cI_0$, differing in at most $K$ positions, such that no witness has both leaf labels in $U(i)\cap U'(j)$.

\emph{Step 3: lists of moves.} For $i\in\cI_0$ let $\cJ(i)$ be the list of moves obtained as follows: for every ordered pair of labels in $U(i)$ that occurs as the leaf pair of some cherry of $H$, record the two moves of that cherry. By (C1) the pair determines the two moves, so $|\cJ(i)|\le2B_1^2=K$. Define $\cJ'(i)$ in the same way from $U'(i)$. These lists depend only on $i$.

\emph{Step 4: choosing the selectors.} Choose a uniform $K$-subset $\Delta$ of $[M]$ and, independently, a uniform $i\in\cI_0$; then choose $j$ uniformly among the members of $\cI_0$ that agree with $i$ outside $\Delta$. We show that with positive probability
\begin{align}
D_J(i)\cap\Delta&\ne\emptyset\quad\text{for every }J\in\cJ(i)\text{ that hits }i, \label{eq:sel1}\\
D_J(i)\cap\Delta&=\emptyset\quad\text{for every }J\in\cJ'(j). \label{eq:sel2}
\end{align}
For fixed $i$, mark one position in each nonempty $D_J(i)$, $J\in\cJ(i)$. At most $K$ positions are marked, so \eqref{eq:sel1} holds with probability at least $\binom MK^{-1}$.

For \eqref{eq:sel2}, fix $\Delta$ and partition $\cI$ into classes according to the coordinates outside $\Delta$. The class $\cO$ of $i$ is chosen with probability $|\cO\cap\cI_0|/|\cI_0|$, and given $\cO$ the selectors $i,j$ are independent and uniform on $\cO\cap\cI_0$. So $j$ is uniform on $\cI_0$, and given $j$ we may view $i$ as the second draw. For $i$ uniform on the whole class $\cO$ of $j$, the coordinates $i_\ell$, $\ell\in\Delta$, are uniform, and $\P(i_\ell\in J_\ell)\le\delta$. A union bound over the $K$ positions of $\Delta$ and the at most $K$ moves of $\cJ'(j)$ shows that \eqref{eq:sel2} fails with probability at most $K^2\delta$, hence at most $K^2\delta/s_\cO$ for $i$ uniform on $\cO\cap\cI_0$, where $s_\cO=|\cO\cap\cI_0|/|\cO|$. Averaging over $j$,
\[
\E\frac1{s_\cO}=\sum_{\cO:\,\cO\cap\cI_0\ne\emptyset}\frac{|\cO\cap\cI_0|}{|\cI_0|}\cdot\frac{|\cO|}{|\cO\cap\cI_0|}\le\frac{|\cI|}{|\cI_0|}\le\frac1\sigma .
\]
By \eqref{eq:delta-choice} the failure probability of \eqref{eq:sel2} is smaller than the probability of \eqref{eq:sel1}, so both hold for some outcome. Fix it; $i$ and $j$ agree outside $\Delta$, so they differ in at most $K$ positions.

\emph{Step 5: conclusion.} Suppose a witness $(x;y,z)$ had both leaf labels in $U(i)\cap U'(j)$. Its move $J=J(xy)$ belongs to $\cJ(i)$ and to $\cJ'(j)$, and it hits $i$ by \cref{lem:bounded-witnesses}. Then \eqref{eq:sel1} gives $D_J(i)\cap\Delta\ne\emptyset$ and \eqref{eq:sel2} gives $D_J(i)\cap\Delta=\emptyset$, a contradiction. Step 2 now finishes the proof.
\end{proof}

\section{The label group and properties (C1), (C2)}\label{sec:group}

The group in \cref{lem:group} is a special case of the chain construction of Otto~\cite{Otto}; a proof is in \cref{app:group}. We read \eqref{eq:no-coset-cycle} as a closed walk in the bipartite incidence graph of elements and left cosets: from $g_j$ through the coset $g_j\Gamma[A_j]$ to $g_{j+1}$, with consecutive cosets on disjoint generator sets and each coset step joining distinct elements. The case $l=2$ says: \emph{two cosets on disjoint generator sets meet in at most one point}. By (i), equal cosets have equal subgroups, hence equal generator sets.

An abelian group with at least two generators never satisfies (ii): $g,\,gs,\,gss',\,gs'$ with $A_j$ alternately $\{s\},\{s'\}$ is a forbidden cycle with $l=4$. In particular, the elementary abelian label group $\{-1,1\}^d$ with its standard generators cannot be used here.

We apply \cref{lem:group} to the union $E$ of the blocks $E_{J,c}$ of Step 4. Then $|\Gamma_{J,c}|\ge m_0+1$. If $g'\ne g$ lies in $g\Gamma_{J,c}$ and in $g\Gamma_{J',c'}$, the two cosets through $g$ use disjoint blocks unless the types agree; by the case $l=2$ they meet only at $g$. So \emph{two columns with different labels admit at most one edge type}.

\begin{proof}[Proof of \cref{lem:coset-change}]
If $|D|<r_k$ then $E_{J,c}\subseteq A_\xi$ by definition, so $g'\in g\Gamma_{J,c}\subseteq gP_\xi$. If $|D|\ge r_k$, the block $E_{J,c}$ is not among those forming $A_\xi$; as blocks are disjoint, $A_\xi\cap E_{J,c}=\emptyset$. The cosets $gP_\xi$ and $g\Gamma_{J,c}$ then meet only at $g$, and $g'\ne g$, so $g'\notin gP_\xi$.
\end{proof}

For the selector coordinate $a=i_T$, \cref{lem:coset-change} says that the coordinate read by the test $Z_k$ at $y$ for the set $T$ changes along $xy$ exactly when $|T\cap D_{J(xy)}(i)|\ge r_k$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  coset/.style={draw,rounded corners=3pt,minimum width=1.05cm,minimum height=0.62cm,fill=blue!7},
  elt/.style={circle,draw,fill=white,inner sep=1pt,minimum size=0.62cm},
  note/.style={font=\footnotesize,text=black!70},
  dis/.style={font=\scriptsize,text=red!60!black}]
\node[coset] (C1) at (0,0) {$\cC_1$};
\node[elt]   (g1) at (1.65,-1.0) {$g_1$};
\node[coset] (L1) at (3.3,0) {$\cL_1$};
\node[elt]   (g)  at (4.95,-1.0) {$g$};
\node[coset] (L2) at (6.6,0) {$\cL_2$};
\node[elt]   (g2) at (8.25,-1.0) {$g_2$};
\node[coset] (C2) at (9.9,0) {$\cC_2$};
\draw[thick] (C1)--(g1)--(L1)--(g)--(L2)--(g2)--(C2);
\node[note,above=2pt of C1,align=center] {changed coordinate\\ at the leaf $y$};
\node[note,above=2pt of L1,align=center] {coset of the\\ type of $xy$};
\node[note,above=2pt of L2,align=center] {coset of the\\ type of $xz$};
\node[note,above=2pt of C2,align=center] {changed coordinate\\ at the leaf $z$};
\draw[<->,red!60!black] ($(C1.south)+(0.25,-0.05)$) .. controls +(0.6,-0.3) and +(-0.6,-0.3) .. ($(L1.south)+(-0.25,-0.05)$);
\draw[<->,red!60!black] ($(L1.south)+(0.25,-0.05)$) .. controls +(0.6,-0.3) and +(-0.6,-0.3) .. ($(L2.south)+(-0.25,-0.05)$);
\draw[<->,red!60!black] ($(L2.south)+(0.25,-0.05)$) .. controls +(0.6,-0.3) and +(-0.6,-0.3) .. ($(C2.south)+(-0.25,-0.05)$);
\node[dis] at (1.65,-0.15) {disjoint};
\node[dis] at (4.95,-0.15) {disjoint};
\node[dis] at (8.25,-0.15) {disjoint};
\node[note] at (1.65,-1.6) {label of $y$};
\node[note] at (4.95,-1.6) {label of $x$};
\node[note] at (8.25,-1.6) {label of $z$};
\end{tikzpicture}
\caption{The incidence path of an ordered cherry $(x;y,z)$ with labels $g,g_1,g_2$. Boxes are left cosets, circles are group elements, and a line means membership. Consecutive cosets use disjoint generator sets: $\cL_1,\cL_2$ because the two edge types differ, and $\cC_j,\cL_j$ by \cref{lem:coset-change}. The end cosets $\cC_1,\cC_2$ come from a point $(u,v)$ of the rectangle $\Lambda(x,y)\times\Lambda(x,z)$.}
\label{fig:coset-path}
\end{figure}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  coset/.style={draw,rounded corners=3pt,minimum width=0.95cm,minimum height=0.58cm,fill=blue!7},
  elt/.style={circle,draw,fill=white,inner sep=1pt,minimum size=0.58cm},
  note/.style={font=\footnotesize,text=black!70}]
\node[coset] (C1) at (0,0) {$\cC_1$};
\node[elt]   (a1) at (1.4,0.9) {$g_1$};
\node[coset] (A1) at (2.8,0.9) {$\cL_1$};
\node[elt]   (a)  at (4.2,0.9) {$g$};
\node[coset] (A2) at (5.6,0.9) {$\cL_2$};
\node[elt]   (a2) at (7.0,0.9) {$g_2$};
\node[elt]   (b1) at (1.4,-0.9) {$g_1'$};
\node[coset] (B1) at (2.8,-0.9) {$\cL_1'$};
\node[elt]   (b)  at (4.2,-0.9) {$g'$};
\node[coset] (B2) at (5.6,-0.9) {$\cL_2'$};
\node[coset] (C2) at (8.4,0) {$\cC_2$};
\draw[line width=2.2pt,orange!70] (C1)--(a1)--(A1)--(a)--(A2)--(a2);
\draw[line width=2.2pt,orange!70] (C1)--(b1)--(B1)--(b)--(B2)--(a2);
\draw[thick] (C1)--(a1)--(A1)--(a)--(A2)--(a2)--(C2);
\draw[thick,dashed] (C1)--(b1)--(B1)--(b)--(B2)--(a2);
\node[note,anchor=west] at (9.1,0.9) {first cherry};
\node[note,anchor=west] at (9.1,-0.9) {second cherry (dashed)};
\node[note,align=center] at (4.2,-1.85) {highlighted: a closed walk with $2$ to $6$ coset steps,\\ consecutive cosets on disjoint generator sets};
\end{tikzpicture}
\caption{Proof of (C2). Two ordered cherries with different label triples but the same end cosets. Here the paths share $\cC_1$, $\cC_2$ and $g_2$, and differ elsewhere. Removing the common initial and terminal segments leaves a closed walk forbidden by \cref{lem:group}. At the join $g_2$ the two continuing cosets $\cL_2,\cL_2'$ are distinct block cosets through one element, so they have different types and disjoint blocks.}
\label{fig:two-paths}
\end{figure}

\begin{proof}[Proof of \cref{lem:C1C2}]
Let $(x;y,z)$ be a cherry with labels $g,g_1,g_2$, and let $\cL_1,\cL_2$ be the cosets through $g$ of the types of $xy$ and $xz$. The types differ, so the blocks are disjoint and $\cL_1\cap\cL_2=\{g\}$. As $g_1\in\cL_1$, $g_2\in\cL_2$ and $g_1,g_2\ne g$, the three labels are distinct.

Let $(\xi_1,\cC_1)\in\Lambda(x,y)$ and $(\xi_2,\cC_2)\in\Lambda(x,z)$; so $\cC_1=g_1P_{\xi_1}$, $\cC_2=g_2P_{\xi_2}$, and by \cref{lem:coset-change} the generator set of $\cC_j$ is disjoint from the block of $\cL_j$. In the incidence graph we get the path of \cref{fig:coset-path},
\[
\cC_1 - g_1 - \cL_1 - g - \cL_2 - g_2 - \cC_2,
\]
in which consecutive cosets have disjoint generator sets. We record three facts.
\begin{itemize}[itemsep=1pt]
\item Each $\cC_j$ uses at least two blocks: the move with all $J_\ell=\emptyset$ is never counted as a hit, so all $R\ge2$ of its blocks lie in every $A_\xi$. Hence $\cC_j$ is not a block coset; in particular $\cC_1\ne\cL_2$ and $\cC_2\ne\cL_1$. Also $\cC_j\ne\cL_j$, since their generator sets are disjoint and nonempty.
\item $\cC_1\ne\cC_2$: otherwise $g_1,g,g_2$ with the cosets $\cL_1,\cL_2,\cC_1$ would be a forbidden cycle with $l=3$.
\item Hence the path is simple.
\end{itemize}

\emph{(C2).} Suppose two ordered cherries with different label triples give paths with the same end cosets $\cC_1,\cC_2$ (this is what a common point of their rectangles means). \Cref{fig:two-paths} shows one configuration. Remove the longest common initial and terminal segments, and join the two remaining segments into a closed walk. There is no immediate reversal, also at the two joins, because the common segments were maximal. Each coset step joins distinct elements. At an element inside a segment, the two cosets are consecutive on one path, hence on disjoint generator sets. At a join that is an element, the two continuing cosets are distinct \emph{block} cosets through that element (the end cosets $\cC_1,\cC_2$ are common to both paths, so a join can only continue into $\cL$'s); distinct block cosets through one element have different types, hence disjoint blocks. At a join that is a coset, the coset simply connects two distinct members, and its neighbours on both sides are consecutive to it on one of the paths. So the closed walk satisfies \eqref{eq:no-coset-cycle}, with at least two and at most six coset steps. This contradicts \cref{lem:group}. Hence the end cosets determine the triple.

\emph{(C1).} Apply the same argument to the shorter paths $g_1-\cL_1-g-\cL_2-g_2$ of two cherries with the same leaf labels. They must coincide, so $g$, $\cL_1$ and $\cL_2$ are determined. By \cref{lem:group}(i) a block coset determines its block, hence the type and the move.
\end{proof}

\section{Sliding windows}\label{sec:windows}

The test index $t(w,i)=\chi(W(w,i))$ is the block with the best window score. Along a column edge, the vector $W$ will be transformed approximately by matrices from the lists of Step 2. This section shows that the index is stable under such transformations, except that the full exchange $Q_k^*$ turns a win of block $k$ into a win of block $0$, the rejection index.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[note/.style={font=\footnotesize,text=black!70}]
\def\ri{1.55}\def\ro{2.15}\def\n{16}
\pgfmathsetmacro{\step}{360/\n}
\foreach \j in {0,...,15}{
  \pgfmathsetmacro{\a}{90-\j*\step}
  \pgfmathsetmacro{\b}{90-(\j+1)*\step}
  \ifnum\j<8 \def\col{blue!12}\else\def\col{orange!15}\fi
  \filldraw[fill=\col,draw=black!50] (\a:\ri) arc (\a:\b:\ri) -- (\b:\ro) arc (\b:\a:\ro) -- cycle;
}
\draw[very thick] (90:\ri-0.15)--(90:\ro+0.15);
\draw[very thick] (-90:\ri-0.15)--(-90:\ro+0.15);
\pgfmathsetmacro{\aa}{90-2*\step}\pgfmathsetmacro{\bb}{90-5*\step}
\draw[line width=2pt,green!50!black] (\aa:\ri) arc (\aa:\bb:\ri) -- (\bb:\ro) arc (\bb:\aa:\ro) -- cycle;
\pgfmathsetmacro{\cc}{90-7*\step}\pgfmathsetmacro{\dd}{90-10*\step}
\draw[line width=2pt,red!70!black] (\cc:\ri) arc (\cc:\dd:\ri) -- (\dd:\ro) arc (\dd:\cc:\ro) -- cycle;
\node[note] at (0,0.35) {circle $k$};
\node[note] at (0,-0.15) {$2d$ positions};
\node[note,anchor=west] at (2.5,1.2) {block $k$};
\node[note,anchor=east] at (-2.5,1.2) {block $0$};
\node[note] at (0,2.55) {join};
\node[note] at (0,-2.55) {join};
\node[note,anchor=west,text=green!40!black] at (2.45,0.25) {window inside a block};
\node[note,anchor=west,text=red!60!black] at (1.2,-2.2) {window across a join};
\end{tikzpicture}
\caption{The circle used for $D^\circ_k$: block $k$ followed by block $0$, here with $d=8$ and windows of length $m=3$. $A_k$ and $A_0$ only use windows inside a block; $D^\circ_k$ also allows windows across the two joins. On $\cG$ the best cyclic window lies inside a block, so $D^\circ_k=\max\{A_0,A_k\}$. A cyclic shift by $d$ positions exchanges the two blocks and preserves $D^\circ_k$.}
\label{fig:circle}
\end{figure}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[cell/.style={draw=black!50,minimum width=0.62cm,minimum height=0.55cm,inner sep=0pt,font=\small},
  hi/.style={cell,fill=teal!20},note/.style={font=\footnotesize,text=black!70}]
\foreach \r/\lab/\word in {0/start/{a,b,c,d,e,f,g,h},1/midway/{a,b,c,h,d,e,f,g},2/one shift/{h,a,b,c,d,e,f,g}}{
  \node[note,anchor=east] at (-0.2,-\r*0.75) {\lab};
  \foreach \x [count=\i] in \word {
    \def\hh{h}\ifx\x\hh \node[hi] at (\i*0.62,-\r*0.75) {$\x$};
    \else \node[cell] at (\i*0.62,-\r*0.75) {$\x$};\fi
  }
}
\draw[red!60!black,thick] (4.65*0.62,0.35)--(4.65*0.62,-1.85);
\node[note,anchor=west,align=left] at (5.9,-0.75) {the entry $h$ moves to the front\\ by adjacent swaps; between swaps\\ every prefix sum changes by at\\ most the difference of two entries};
\end{tikzpicture}
\caption{A partial cyclic shift on a circle with $2d=8$ positions; the vertical line is a join. Each adjacent swap is itself performed by $2q_0$ reflections that rotate the two entries together with the extra coordinate. This is why recorded matrices change $D^\circ_k$ by at most $10\cinf/\sqrt m$ (\cref{lem:exchange}).}
\label{fig:shift}
\end{figure}

\begin{proof}[Proof of \cref{lem:good-set}]
\emph{(i)} By \eqref{eq:gauss-tail}, (i) fails with probability at most $2pe^{-\sqrt d/2}<\tau/4$ for large $d$.

\emph{(ii)} Write a Gaussian block as $v=\Xi\one/\sqrt d+v^\perp$ with $v^\perp\perp\one$. By orthogonal invariance $\Xi$ is standard normal and independent of $v^\perp$. Every window has $m$ coordinates, so every window sum contains the same term $\Xi m/\sqrt d$, and
\[
A(v)=\sqrt{m/d}\,\Xi+A(v^\perp).
\]
Given $v^\perp$, $A(v)$ has a density at most $(2\pi m/d)^{-1/2}\le(\pi\beta)^{-1/2}$ for large $d$. The $L+1$ block scores are independent with the same continuous law, so $\chi(V)$ is uniform. Conditioning on one score, two scores are within $\gamma$ of each other with probability at most $2\gamma/\sqrt{\pi\beta}$. Choose $\gamma$ so that the sum of this over all pairs is less than $\tau/4$.

\emph{(iii)} On a circle the best window is almost surely unique, since two different window sums differ by a nonzero linear form. By cyclic symmetry each of the $2d$ starting positions is best with probability $1/(2d)$, and exactly $2(m-1)$ windows cross one of the two joins. Over the $L$ circles the failure probability is at most $L(m-1)/d<L\beta<\tau/4$.
\end{proof}

\paragraph{Reflections.} For a unit vector $u$, $S_u$ is orthogonal and $S_u^2=I$. If $Q'=S_uQ$ and each $U_i\in\{Q,Q'\}$, then
\begin{equation}\label{eq:reflection-sum}
\sum_iU_iv_i=Q\sum_iv_i+cu\qquad\text{for a scalar }c,
\end{equation}
since $Q'v-Qv=-2\ip u{Qv}u$. So a mixture of two consecutive matrices differs from a single one only in the direction $u$. Every reflection in Step 2 has a normal $v\in\{e,u\}$ with $\|\Pi v\|\le\sin\phi\le\kappa$: the normal is nearly the extra coordinate, which does not enter any score.

We use the choices in Steps 1 and 2 of the construction.

Since consecutive lists share the identity, two consecutive values $F(s-1),F(s)$ always belong to one list, so \cref{lem:exchange} applies to them.

\begin{proof}[Proof of \cref{lem:exchange}]
\emph{Step 1: recorded matrices barely change $D^\circ_k$.} We claim that for every matrix $Q$ of the $k$-th list and every $y\in\cG$,
\begin{equation}\label{eq:Dk-stable}
|D^\circ_k(Qy)-D^\circ_k(y)|\le10\cinf/\sqrt m .
\end{equation}
The matrix $Q$ acts only on blocks $k,0$ and the extra coordinate. Write the circle string of $y$ as $x_1,\dots,x_{2d}$; all entries, and the extra coordinate, are below $\cinf$ in absolute value. Completed cyclic shifts permute the circle and preserve $D^\circ_k$. (\Cref{fig:shift} shows a partial shift.) Within a shift, after some completed swaps the string reads $x_1,\dots,x_{j-1},x_{2d},x_j,\dots,x_{2d-1}$. Every prefix sum has changed by at most $2\cinf$, so every window sum by at most $4\cinf$; a wrapping window is handled through its complement, since the total is preserved. During an unfinished swap, only two entries and the extra coordinate move, by a rotation preserving their joint norm, which is at most $\sqrt3\cinf$; this changes a window sum by at most $2(1+\sqrt3)\cinf<6\cinf$. Dividing by $\sqrt m$ gives \eqref{eq:Dk-stable}.

\emph{Step 2: the perturbation.} By \eqref{eq:reflection-sum}, $y'=Qy+cv+z$, where $v$ is the normal of the reflection with $Q'=S_vQ$, and $c=0$ if $Q=Q'$. Here $|c|=\|y'-Qy-z\|\le2\sqrt p\,\cinf+\lambda$. Hence $\|\Pi(y'-Qy)\|\le|c|\kappa+\lambda<\gamma/5$ by \eqref{eq:kappa-lambda}. Scores depend only on $\Pi y$ and are $1$-Lipschitz. With \eqref{eq:Dk-stable} and \eqref{eq:window-d}, $D^\circ_k$ changes by less than $2\gamma/5$ from $y$ to $y'$, and every score of a block outside $\{0,k\}$ changes by less than $\gamma/5$ (these blocks are fixed by $Q$).

\emph{Step 3: competitors.} At $y$ and at $y'$, $D^\circ_k$ is the larger of the scores of blocks $0$ and $k$, by (iii) of Step 1. Treat blocks $0,k$ as one competitor with score $D^\circ_k$. At $y$ all competitors are separated by more than $\gamma$, by (ii), and the changes of Step 2 total less than $3\gamma/5$. So the winning competitor is the same at $y$ and $y'$. If it is a block outside $\{0,k\}$, $\chi(y)=\chi(y')$. If it is $\{0,k\}$ and both indices are nonzero, both equal $k$.

\emph{Step 4: the full exchange.} If every $U_i=Q_k^*$, then $y'=Q_k^*y+z$, and $Q_k^*$ swaps blocks $0$ and $k$ exactly. If $\chi(y)=k$, block $0$ of $Q^*_ky$ has the winning score with margin more than $\gamma$, and $z$ changes scores by less than $\gamma/5$, so $\chi(y')=0$. Hence a common nonzero index is not $k$.

\emph{Last claim.} At distance at most $\lambda<\gamma/5$ all scores change by less than $\gamma/5$, and the margins exceed $\gamma$.
\end{proof}

\section{Arrays and the permutations \texorpdfstring{$\cR_J$}{RJ}}\label{sec:arrays}

\begin{proof}[Proof of \cref{lem:alphabet}]
Orthonormalise $p$ independent standard Gaussian vectors by Gram--Schmidt; they are almost surely independent. The resulting matrix $U$ is orthogonal, and since the procedure commutes with orthogonal maps, $QU$ has the law of $U$ for every orthogonal $Q$. Cover $\Oset(p)$ by finitely many cells $B_1,\dots,B_f$ of positive probability and diameter at most $\omega$ (in operator norm), and pick $P_a\in B_a$. For $Q^2=I$ let $p^Q_{ab}=\P(U\in B_a,\ QU\in B_b)$. The matrix $(p^Q_{ab})$ is symmetric, because $(U,QU)$ and $(QU,U)=(QU,Q(QU))$ have the same law, and its row sums $\P(U\in B_a)$ do not depend on $Q$. If $p^Q_{ab}>0$ then some $U\in B_a$ has $QU\in B_b$, so $\|QP_a-P_b\|\le2\omega$.

Only finitely many zero patterns occur among the matrices $p^Q$; keep one matrix for each. The conditions ``symmetric, prescribed zero pattern, positive elsewhere, common row sums, total mass one'' form a finite linear system with rational coefficients and a real solution, so it has a rational solution satisfying the same strict inequalities. Clear denominators to get integer matrices $(n_{ab})$ with common row sums $n_a$. Give cell $a$ exactly $n_a$ letters, all mapped to $P_a$. For a given $Q$, use the integer matrix with the zero pattern of $p^Q$: split the letters of cell $a$ into sets of sizes $n_{ab}$, match the set indexed by $(a,b)$ bijectively with the set indexed by $(b,a)$ for $a<b$, swap matched letters, and fix the diagonal sets. This is an involution, and every swap uses a positive entry of $p^Q$.
\end{proof}

We use \cref{lem:alphabet} with $\omega=\omega_\cA=\Tn^{-3}$; this is the alphabet of Step 6.

\begin{proof}[Proof of \cref{lem:RJ}]
\emph{Permutation.} The original array can be recovered from $w'$: signs are flipped back, and letters are recovered in increasing order of prefix length, since $Q$ in \eqref{eq:Qletter} depends only on original letters of shorter prefixes and $\sigma_Q$ is an involution. As $|J_\ell|\le\delta q_\ell<q_\ell$, some sign flips, so there are no fixed points.

\emph{Signs.} $\eps_{\ell,i_\ell}$ is flipped exactly when $\ell\notin D$, so $b_0(w',i)+b_0(w,i)=\frac2{\sqrt M}\sum_{\ell\in D}\eps_{\ell,i_\ell}$.

\emph{Vectors.} Fix $T$ and $i$, let $U_j$ and $U'_j$ be the products \eqref{eq:UT} for $w$ and $w'$, and put $u_j=|T_j\setminus D|$, the number of misses among the first $j$ positions of $T$. We claim
\[
\|U'_j-F(h-u_j)U_j\|\le2j\omega_\cA .
\]
This holds for $j=0$. If position $\ell_j$ is a hit, the letter is unchanged, $u_j=u_{j-1}$, and both products get the same factor on the right. If it is a miss, $u_j=u_{j-1}+1=:u$, and the new letter $\sigma_Q(w_{T,j,i_{T_j}})$ represents $QP(w_{T,j,i_{T_j}})$ within $2\omega_\cA$, with $Q$ as in \eqref{eq:Qletter} for the prefix $a=i_{T_j}$. Since
\[
F(h-u+1)\,U_{j-1}\,Q=F(h-u)\,U_{j-1},
\]
the error grows by at most $2\omega_\cA$ (orthogonal factors preserve the operator norm). At $j=h$ we have $F(h-u_h)=F(|T\cap D|)$. Applying to $Y_T$, summing, dividing by $\sqrt{\Tn}$ and using \eqref{eq:YT-bound} gives the bound $2h\omega_\cA\Tn^{-1/2}\cdot\Tn^2=2h\Tn^{-3/2}$.
\end{proof}

Note that $Q$ in \eqref{eq:Qletter} uses only the prefix $a$ of the selector, so the same update serves all selectors reading the same letter. This is what makes \eqref{eq:W-transform} hold for all $i$ at once.

\paragraph{Low, high and near thresholds.} Recall $\mu_D=h|D|/M$, the mean of $|T\cap D|$ for a uniform $T\in\cT$. Since consecutive thresholds differ by a factor larger than four, at most one threshold is near for a given $D$.

\begin{proof}[Proof of \cref{lem:exceptional}]
Apply \cref{lem:hypergeo} to each threshold, high or low, and sum. Every threshold is at least $M^{1/50}$, and their number does not depend on $M$.
\end{proof}

The choice $h=\lceil M^{9/10}\rceil$ has two effects. A bounded number of selector positions meets only a vanishing fraction of the sets $T$, since a fixed position lies in a fraction $h/M$ of them. And if $|D|>M^{2/5}$ then $\mu_D>M^{3/10}$, so every threshold (all are below $M^{1/4}$) is low; while if $|D|\le M^{2/5}$, \eqref{eq:b0-flip} says that $b_0$ almost exactly changes sign.

\section{Cross density and property (C3)}\label{sec:C3}

\begin{proof}[Proof of \cref{lem:density}]
Choose the $Y_T$ independent standard Gaussian, independently of a random profile and a uniform column $(g,w)$. Since $\E\|Y_T\|\le\sqrt p$, \eqref{eq:YT-bound} fails with probability at most $\sqrt p/\Tn$; on that event count the density as zero.

Fix $i,g,w$. The matrices in \eqref{eq:UT} are then fixed and orthogonal, so the $v_T(w,i)$ are independent standard Gaussian vectors, and $W(w,i)$ is standard Gaussian. By \cref{lem:good-set}, $t=\chi(W)$ is uniform on $\{0,\dots,L\}$ and $\P(W\notin\cG)<\tau$. The sign $b$ is fixed, and each $Z_k$ is standard normal and independent of $W$. So $\P(t\ne0,\ bZ_t>0)=L/(2(L+1))$, and $\P(|Z_k|\le\tau)\le2\tau/\sqrt{2\pi}<\tau$ for each $k$. Averaging over $w$, $b_0$ is a normalised sum of $M$ fair signs, and $\P(|b_0|\le\tau)\le2\tau+o_M(1)$ by \cref{lem:atoms}.

For (A2)--(A4), condition on $i,g,w$. Each scalar partial sum, and each coordinate of a vector partial sum, taken over a prescribed fraction $\vartheta$ of the sets $T$, is centred normal with variance $\vartheta$; this includes $W_D[\cU]$, because the matrices $F(|T\cap D|)$ are fixed and orthogonal. By \eqref{eq:gauss-tail}, such a sum exceeds $\eta$ in norm with probability at most $2p\exp(-\eta^2/(2p\vartheta))$.
\begin{itemize}[itemsep=1pt]
\item In (A2), $\vartheta\le Kh/M=O(M^{-1/10})$. There are at most $(K+1)M^K$ sets $\Delta$ and $L$ values of $k$, so the total failure probability is $o_M(1)$.
\item In (A3) and (A4) every sum is over a subset of $\cE_D$, so $\vartheta\le\exp(-cM^{1/50})$ by \cref{lem:exceptional}. The bound $2p\exp(-\eta^2\exp(cM^{1/50})/(2p))$ is doubly exponentially small, and summing over at most $4^M$ choices of $D,\Delta$ and all $k$ still gives $o_M(1)$.
\end{itemize}
On the event (A1), $bZ_t>0$ implies $bZ_t>\tau$ when $t\ne0$. Subtracting all losses and using the independent retention of $g$ with probability $\nu$ gives the bound in expectation over the $Y_T$. Some realisation satisfying \eqref{eq:YT-bound} does at least as well, since failures of \eqref{eq:YT-bound} were counted as zero.
\end{proof}

From now on the $Y_T$ are fixed as in \cref{lem:density}; the rest of this section only uses \eqref{eq:YT-bound}.

\begin{proof}[Proof of \cref{lem:edge-effect}]
\emph{(i)} Let $\Delta=\{\ell:i_\ell\ne j_\ell\}$ and let $(g,w)$ be the column. The two values of $b_0$ differ by at most $2K/\sqrt M<2\tau$ and both exceed $\tau$ in absolute value by (A1), so the signs agree. The summands of $W(w,i)$ and $W(w,j)$ with $T\cap\Delta=\emptyset$ coincide, since $v_T$ depends only on the selector restricted to $T$. By (A2) for both pairs, $\|W(w,i)-W(w,j)\|\le2\eta<\lambda$. Both vectors lie in $\cG$, so they have the same index by \cref{lem:exchange}.

\emph{(ii)} Put $D=D_J(i)$. If $|D|>M^{2/5}$ every threshold is low. Otherwise \eqref{eq:b0-flip} gives $|b_0(w',i)+b_0(w,i)|\le2M^{-1/10}$, and both values exceed $\tau$ in absolute value, so the signs at the two ends are \emph{opposite}. Orient the edge so that $w'=\cR_Jw$, and let $W=W(w,i)$, $W'=W(w',i)$.

For $T\notin\cE_D$, $|T\cap D|$ is at least every low threshold and below every high threshold. So $F(|T\cap D|)$ includes all operations with low thresholds and none with high thresholds, and only the operation with the near threshold, if any, is in doubt. Hence the matrices $F(|T\cap D|)$, $T\notin\cE_D$, take one value or two consecutive values of a single list. If the near threshold is a dummy $r_k$, both possible values equal $Q_k^*$. Pick one matrix $Q$ used off $\cE_D$ and replace the matrices on $\cE_D$ by $Q$; by (A3) this costs at most $\|W_D[\cE_D]\|+\|QW[\cE_D]\|\le2\eta$. Together with \eqref{eq:W-transform}, $W,W'$ satisfy \eqref{eq:perturbed} with $v_i=v_T(w,i)/\sqrt{\Tn}$ and $\|z\|\le2\eta+2h\Tn^{-3/2}<\lambda$.

Both indices are nonzero, since both ends lie in $\cN(i,X)$. By \cref{lem:exchange} they are equal, say to $t$, and $r_t$ is not near: if it were, all matrices would be $Q_t^*$, and the common index would differ from $t$. Suppose $r_t$ were high. Then by \cref{lem:coset-change} the terms of $Z_t$ with $|T\cap D|<r_t$ read the same coordinates at both ends, and the remaining partial sums are at most $\eta$ in absolute value at each end by (A4). So the two values of $Z_t$ differ by at most $2\eta$. But $bZ_t>\tau$ at both ends with opposite signs $b$, so they differ by more than $2\tau>2\eta$. Hence $r_t$ is low.
\end{proof}

\begin{proof}[Proof of \cref{prop:C3}]
Let $x,y\in\cN(i,X)$ and $y\in\cN(j,X')$, where $xy$ is an edge of move $J$ and $\Delta=\{\ell:i_\ell\ne j_\ell\}$ has $|\Delta|\le K$. Put $D=D_J(i)$. By \cref{lem:edge-effect} both profiles use the same $b$ and $t$ at $y$, and $r_t$ is low for $D$. Hence $|D|\ge\mu_D>2r_t>K$ for large $M$, so $D$ contains a position $\ell\notin\Delta$; there $j_\ell=i_\ell\in J_\ell$. So $J$ hits both selectors.

In each of the two signed sums $bZ_t$ at $y$ keep only the terms with
\begin{equation}\label{eq:kept}
T\cap\Delta=\emptyset,\qquad|T\cap D|\ge r_t .
\end{equation}
The first condition makes the coordinates of the two sums agree, since $i_T=j_T$. The second puts them in $\Lambda(x,y)$, by \cref{lem:coset-change}. The omitted terms are those in $\cT_\Delta$ and those missing $\Delta$ with fewer than $r_t$ hits; by (A2) and (A4) (with the same $D$ for both profiles) each part contributes at most $\eta$ in absolute value. If $\cU$ is the common set of kept $T$ and $\Xi=X+X'$, adding the two inequalities and using $|\cU|\le\Tn$ gives
\[
\tau<2\tau-4\eta<\frac{b}{\sqrt{\Tn}}\sum_{u\in\cU}\Xi_u\le\Big(\sum_{u\in\Lambda(x,y)}\Xi_u^2\Big)^{1/2},
\]
where $u$ runs over the coordinates read for $T\in\cU$. This is \eqref{eq:C3}.
\end{proof}

\section{The column graph and property (G1)}\label{sec:column}

We now choose the alphabet sizes $q_\ell$ and the edges of $H$. The cross-neighbourhoods $\cN(i,X)$ do not depend on the edges, so everything proved in \cref{sec:C3} holds for any such choice.

\begin{proof}[Proof of \cref{lem:moves-in-families}]
Group the variables of an array by their \emph{last position}: the sign $\eps_{\ell,c}$ belongs to group $\ell$, and the letter $w_{T,j,a}$ to group $\ell_j=\max T_j$. The variables of the first $\ell$ groups depend only on $q_1,\dots,q_\ell$, since a letter is indexed by a prefix of $T$. Their update under $\cR_J$ depends only on $J_1,\dots,J_\ell$ and on the original variables of these groups.

Fix group $\ell$, the variables of earlier groups and the sets $J_1,\dots,J_{\ell-1}$. Group $\ell$ splits into $q_\ell$ \emph{blocks} according to the last selector value $c\in[q_\ell]$: the sign $\eps_{\ell,c}$ and the letters with $a_\ell=c$. On block $c$ the update is the identity if $c\in J_\ell$. Otherwise it flips the sign and replaces each letter by its image under an involution $\sigma_Q$ that depends only on the fixed earlier data and on the indices of the letter. So the update applies a fixed involution to every block $c\notin J_\ell$, and these involutions commute.

We induct on the number $\ell$ of groups, allowing any target density. For $\ell=0$ there is one empty array, fixed by every move. For the step, choose $q_1,\dots,q_{\ell-1}$ by the assertion for $\ell-1$ with target $b_*/2$. Write an array as $(x,y)$ with $y$ the variables of group $\ell$. If a family $\cA_0$ has density at least $b_*$, then for at least a fraction $b_*/2$ of the values $y$ the section $\{x:(x,y)\in\cA_0\}$ has density at least $b_*/2$, and contains $x$ and $x'=\cR_{(J_1,\dots,J_{\ell-1})}x$ for some sets $J_1,\dots,J_{\ell-1}$. The number $P$ of possible data $(x,x',J_1,\dots,J_{\ell-1})$ is finite and does not depend on $q_\ell$. So for one fixed choice of these data, the set
\[
\mathsf B=\{y:(x,y)\in\cA_0\text{ and }(x',y)\in\cA_0\}
\]
has density at least $b=b_*/(2P)$.

Start from a uniform $y_0$. For a binary word $\beta$ of length $q_\ell$, apply the block involution (computed from the fixed earlier data $x$) on exactly the blocks $c$ with $\beta_c=1$. For each fixed $\beta$ this preserves the uniform distribution, so for some $y_0$ at least a fraction $b$ of the words lead into $\mathsf B$. Take $q_\ell$ so large that \cref{lem:words} applies with $b$ and $\delta$, and choose two such words agreeing in at most $\delta q_\ell$ positions; let $J_\ell$ be their agreement set. Their outputs $y,y'\in\mathsf B$ differ by the block involutions on the blocks outside $J_\ell$. So the update with $J=(J_1,\dots,J_\ell)$ maps $(x,y)$ to $(x',y')$, and both lie in $\cA_0$.
\end{proof}

We use the transition probabilities $P_{J,c}(x,y)$ and $P(x,y)$ defined in Step 9 of the construction.

\begin{proof}[Proof of \cref{lem:step-mixes}]
Fix $c$ and put $\gamma_0=\rho/(4|\cJ|)$. For each $J$, partition $V$ into the cells $\{(g',w):g'\in g\Gamma_{J,c}\}$. Remove from $A$ every point that, for at least one $J$, lies in a cell where $A$ has density below $\gamma_0$. For one partition this removes at most $\gamma_0|V|$ points, so over the $|\cJ|$ partitions at most $\rho|V|/4$, and the remaining set $A'$ has $|A'|\ge3\rho|V|/4$.

For each label $g$, the arrays $w$ with $(g,w)\in A'$ but $(g,\cR_Jw)\notin A'$ for every $J$ form a family of density less than $\rho/4$ in $\cW$: otherwise \cref{lem:moves-in-families} would give two of its members $w,\cR_Jw$, contrary to its definition. So at least $\rho|V|/2$ points $(g,w)\in A'$ have a move $J$ with $(g,\cR_Jw)\in A'$. From such a point, given $c$, the step chooses this $J$ and the forward direction with probability at least $1/(2|\cJ|)$. The cell of $(g,\cR_Jw)$ has $A$-density at least $\gamma_0$, and the new label is uniform in it, so the step lands in $A$ with conditional probability at least $\gamma_0$. Averaging over $c$ gives the claim with $\ell_0=\rho\gamma_0/(4|\cJ|)$.
\end{proof}

\begin{proof}[Proof of \cref{prop:column-graph}]
Choose $D_0$ with $D_0\ell_0/4>\log2+1$, then $R>\max\{2,D_0\}$ with $D_0^2/(2R)<\rho/4$, and $m_0$ with $1/(m_0+1)<\ell_0/2$. This is possible because \cref{lem:step-mixes} is uniform in $R$ and $m_0$. Build the blocks and the group of Step 4 for these parameters; increasing $m_0$ if necessary we may assume $e^{-|V|}<1/4$, since $|V|\ge|\Gamma|\ge m_0+1$.

For each unordered pair $x,y$ with different labels and each type $(J,c)$, put an edge of that type independently with probability $D_0P_{J,c}(x,y)\le D_0/R<1$. Only edges allowed by \eqref{eq:edge-rule} can appear, and a pair with different labels has at most one allowed type, so the result is a simple graph with a type on each edge.

\emph{Independence.} From any starting point, the steps that keep the label have total probability at most $1/(m_0+1)$, since $|\Gamma_{J,c}|\ge m_0+1$. So for $|A|\ge\rho|V|$ the sum of the edge probabilities inside $A$ is at least $\frac{D_0}2(\ell_0-\frac1{m_0+1})|V|\ge D_0\ell_0|V|/4$. Hence $A$ spans no edge with probability at most $\exp(-D_0\ell_0|V|/4)$, and a union bound over at most $2^{|V|}$ sets shows that with probability more than $3/4$ every such $A$ spans an edge.

\emph{Distinct types.} Call two distinct edges at a vertex a \emph{conflict} if their types have the same $c$. For fixed $c$ the edge probabilities at a vertex sum to at most $D_0/R$, so the expected number of conflicting pairs at a vertex is at most $\frac12\sum_{c=1}^R(D_0/R)^2=D_0^2/(2R)<\rho/4$. By Markov's inequality, with probability more than $3/4$ at most $\rho|V|$ vertices have a conflict.

Fix an outcome with both properties and delete all edges at vertices with a conflict. The remaining edges at each vertex have distinct values of $c$, hence distinct types. An independent set of the new graph, minus the at most $\rho|V|$ conflict vertices, is independent in the sampled graph and so has fewer than $\rho|V|$ vertices. Thus $\alpha(H)\le2\rho|V|$.
\end{proof}

\section{Proof of the main theorem}\label{sec:proof}

It suffices to consider $\eps,\zeta\in(0,1)$. Choose $\rho\in(0,1/12)$ with $2\sqrt{3\rho}<\eps$ and $\rho/2<\zeta$. Choose the parameters in the order of Step 0.
\begin{enumerate}[label=(\arabic*),itemsep=1pt]
\item $L$, $\nu$ and $\tau<1/10$ satisfying \eqref{eq:density-choice}.
\item $K=K(\rho,\nu,\tau)$ from \cref{prop:compatible}.
\item $\beta$, $\gamma$ and $d$ as in Step 1, \cref{lem:good-set} and \eqref{eq:window-d}; then $\kappa,\lambda$ by \eqref{eq:kappa-lambda}, $q_0$, the reflection lists and the threshold exponents of Step 2.
\item $M>K$, large enough for \cref{lem:exceptional,lem:edge-effect,prop:C3} and for the error in \cref{lem:density} to be below $\rho/2$.
\item The alphabet of \cref{lem:alphabet} with $\omega_\cA=\Tn^{-3}$, and $\delta<1/2$ satisfying \eqref{eq:delta-choice}.
\item $q_1,\dots,q_M$ by \cref{lem:moves-in-families} with $b_*=\rho/4$; this fixes $\cJ$.
\item $R,m_0$, the group $\Gamma$ and the column graph $H$ by \cref{prop:column-graph}.
\item The vectors $Y_T$ by \cref{lem:density}.
\end{enumerate}
Now check the hypotheses of \cref{prop:reduction} for $H$ and $\cN=\cN(i,X,S)$ with a random profile.
\begin{itemize}[itemsep=1pt]
\item (G1) is \cref{prop:column-graph}.
\item (G2): by \cref{lem:density}, \eqref{eq:density-choice} and step (4), $\E|\cN|/|V|\ge\frac12-\frac\rho2-\frac\rho2$.
\item (G3): $H$ satisfies (C1) and (C2) by \cref{lem:C1C2}, and (C3) by \cref{prop:C3}. A family of neighbourhoods of probability at least $\rho$ is the image of a family of profiles of probability at least $\rho$, so \cref{prop:compatible} gives two compatible neighbourhoods in it.
\end{itemize}
\Cref{prop:reduction} gives, for all large $n$, an $\Oct$-free graph on $n$ vertices with $\alpha(G)\le(2\sqrt{3\rho}+o(1))n<\eps n$ and $e(G)\ge(1/8-\rho/2-o(1))n^2>(1/8-\zeta)n^2$. Together with the known upper bound~\cite{EHSS83}, this proves \cref{thm:main}. \qed

\section{Concluding remarks}
The density in our construction comes from retention with probability $\nu$,
a nonzero test index (probability $L/(L+1)$), and a positive signed Gaussian
test (probability $1/2$), up to the small admissibility losses.
The rejection index is shared by all tests. Its cost tends to zero as
$L$ tends to infinity. The proof does not give a useful quantitative rate:
the label group, alphabet sizes and number of test summands are very large.

\section*{AI declaration}
ChatGPT (Astra 6.3) was used in developing the proof and preparing the manuscript.

\appendix
\section{Proof of the group lemma}\label{app:group}

We follow the short-chain argument of Otto~\cite{Otto}, specialised to disjoint consecutive generator sets. Call the elements of $E$ \emph{colours}. For a group $\Gamma'$ generated by involutions indexed by $E$ and $A\subseteq E$, the Cayley graph of $\Gamma'[A]$ has vertex set $\Gamma'[A]$ and a step of colour $e$ from $x$ to $xe$ for each $e\in A$.

\emph{Chains.} A \emph{chain} consists of $l$ disjoint copies of the Cayley graphs of $\Gamma'[A_1],\dots,\Gamma'[A_l]$, where $1\le l\le6$, the $A_j$ are nonempty and $A_j\cap A_{j+1}=\emptyset$; one point of each copy is identified with one point of the next copy, and the two attachment points of each interior copy are distinct. There are no other identifications. Each colour acts on the chain as a permutation: follow the step of that colour where it exists, and fix all other points. This is well defined at an attachment point, because the colour sets of consecutive copies are disjoint. Each colour permutation is an involution. We say that $\Gamma'$ \emph{acts on} the chain if every word with value $1$ in $\Gamma'$ acts trivially on it.

\emph{Construction.} Start with $\Gamma_0=\{0,1\}^E$ (unit vectors as generators). In stages $k=1,\dots,|E|$ we build groups with the same generators, each mapping onto the previous one with generators preserved. Suppose the current group $\Gamma'$ acts on every chain built from $\Gamma'$ with fewer than $k$ colours in each copy (for $k=1$ there are no such chains, since every $A_j$ is nonempty). Take the disjoint union of the Cayley graph of $\Gamma'$ and of all chains built from $\Gamma'$ with at most $k$ colours in each copy; there are finitely many. Let $\Gamma''$ be the permutation group generated by the simultaneous colour steps on this union. Restricting to the Cayley graph of $\Gamma'$ gives a surjection $\Gamma''\to\Gamma'$ preserving generators.

\emph{Claim: $\Gamma''[S]\to\Gamma'[S]$ is an isomorphism for $|S|\le k$.} It suffices that a word in the colours of $S$ with value $1$ in $\Gamma'$ acts trivially on every chain used above. Keep only the steps with colours in $S$. Inside the copy of $\Gamma'[A_j]$ the components are left translates of the Cayley graph of $\Gamma'[A_j\cap S]$. If $|A_j\cap S|=k$ then $A_j=S$, the neighbouring copies have no colours in $S$, and the whole copy is one component, on which the word acts by right multiplication in $\Gamma'[S]$, hence trivially. Every other nontrivial component is a chain of at most six pieces with fewer than $k$ colours each: a path leaving a copy in one direction can only come back through the same point, a piece with no colour in $S$ cannot link its two neighbours (their attachment points are distinct), and removing singleton end pieces leaves a chain of smaller Cayley graphs. By the induction hypothesis the word acts trivially there, and isolated points are fixed.

Consequently chains with at most $k$ colours per copy built from $\Gamma''$ are isomorphic, colours preserved, to chains used in the construction of $\Gamma''$, on which every word with value $1$ in $\Gamma''$ acts trivially. So $\Gamma''$ acts on all chains with at most $k$ colours per copy, and the induction continues. The final group $\Gamma$ acts on all chains. Its generators are distinct involutions, and distinct subsets of $E$ generate distinct subgroups, as one sees by mapping down to $\{0,1\}^E$. This gives \cref{lem:group}(i).

\emph{No short coset cycles.} Suppose $g_1,\dots,g_l,g_{l+1}=g_1$ violate \eqref{eq:no-coset-cycle}. Choose a word in the colours of $A_j$ representing $g_j^{-1}g_{j+1}\ne1$. Build the linear chain of copies of the Cayley graphs of $\Gamma[A_1],\dots,\Gamma[A_l]$, attaching the end point of the $j$-th word (started at the identity of the $j$-th copy) to the identity of the next copy. This is allowed, since no word returns to its starting point. Applying the words in turn moves the identity of the first copy to the end point of the last word in the last copy, a different point. But the product of the words is $(g_1^{-1}g_2)(g_2^{-1}g_3)\cdots(g_l^{-1}g_1)=1$, so it must fix the chain. This contradiction proves \cref{lem:group}(ii).

\clearpage
\section{Parameters at a glance}\label{app:params}

\begin{table}[h!]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Value or condition & Role\\
\midrule
$\eps,\zeta$ & targets & $\alpha(G)<\eps n$, $e(G)>(\frac18-\zeta)n^2$\\
$\rho$ & $<1/12$, $2\sqrt{3\rho}<\eps$, $\rho/2<\zeta$ & master error\\
$L$ & large & number of tests; index $0$ rejects\\
$\nu$ & close to $1$ & retention probability of a mask\\
$\tau$ & small, $<1/10$, \eqref{eq:density-choice} & threshold of the Gaussian test\\
$K$ & $2B_1^2$ (\cref{prop:compatible}) & selectors differ in at most $K$ positions\\
$C,B_0,B_1$ & $C_{\rho/4}$, $\lceil(2C/\tau)^4\rceil$, \cref{lem:omit} & witnesses and omitted labels\\
$\beta,\gamma$ & $\beta<\min\{\frac14,\frac\tau{4L}\}$; \cref{lem:good-set} & window fraction; score gap\\
$d,m,p$ & $d$ large, $m=\lfloor\beta d\rfloor$, $p=(L+1)d+1$ & block length, window length, dimension\\
$\cinf$ & $d^{1/4}$ & coordinate bound in $\cG$\\
$\kappa,\lambda$ & \eqref{eq:kappa-lambda} & reflection normals; perturbation tolerance\\
$\eta$ & $\min\{\tau,\lambda\}/20$ & admissibility tolerance\\
$M,h$ & $M$ large, $h=\lceil M^{9/10}\rceil$ & selector positions; size of the sets $T$\\
$\cT$ & $h$-subsets of $[M]$ & index of the summands\\
$r_k$ & $\lceil M^{\alpha}\rceil$, $\alpha\in(\frac1{50},\frac14)$ & threshold of test $k$\\
$\omega_\cA$ & $\Tn^{-3}$ & accuracy of the matrix alphabet\\
$\delta$ & \eqref{eq:delta-choice}, $<1/2$ & size of moves\\
$q_\ell$ & \cref{lem:moves-in-families} & selector alphabets\\
$R,m_0$ & \cref{prop:column-graph} & types per move; block size\\
$N$ & multiple of $v(F_0)|V|$, $2N\approx n$ & size of each half\\
\bottomrule
\end{tabular}
\caption{The parameters, in the order of choice of Step 0.}
\label{tab:params}
\end{table}

\end{document}